\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,booktabs,graphicx,tikz,float,placeins,needspace}
\usepackage[margin=1in]{geometry}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Escaping sets of exponential sums and the algebraic independence of critical orbits},
  pdfauthor={Xing-Yu Li}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{question}{Question}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\trdeg}{trdeg}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\area}{\operatorname{area}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}
\title[Escaping sets and critical orbits]{Escaping sets of exponential sums and the algebraic independence of critical orbits}
\date{}

\begin{document}
\raggedbottom

\author{Xing-Yu Li}
\address{Department of Mathematics, The University of Manchester,
Oxford Road, Manchester M13 9PL, United Kingdom}
\begin{abstract}
Bergweiler and Rempe asked whether a finite exponential sum tending
to zero in a sector has an escaping set of zero area, or at least
a fast escaping set of zero area. We disprove the first assertion
by constructing a seventeen-term sum with a slowly escaping
wandering domain. We give an independent proof of the second and
show that finite exponential sums with nonzero frequencies have
no Baker domains.

In a two-parameter family we obtain such examples on a Cantor set of
positive Hausdorff dimension in every open rectangle of the parameter region.
For each such parameter, the wandering domain and every component
in its forward orbit are bounded and strictly convex with smooth
boundaries. We use Pell's equation to select critical points
\(c_j\) for which \(f^3(c_j)\) is exponentially close to \(c_{j+1}\).
At the same time, Ax's theorem allows us to arrange that all
critical orbit entries are jointly algebraically independent.
In suitable conformal disk coordinates, the three-step returns
converge uniformly to \(z\mapsto z^2\). Nevertheless, they cannot
be represented as compositions of maps from a fixed finite family
of proper holomorphic self-maps of the disk of degree at least two,
even after grouping successive returns and allowing quasiconformal
changes of coordinates on the whole disks.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
How large is the set of points that escape to infinity under iteration? For a transcendental entire function \(f\), its
\textit{escaping set} is
\[
 I(f)=\{z\in\C:f^n(z)\to\infty\text{ as }n\to\infty\},
\]
where \(f^n\) denotes the \(n\)-th iterate. We write \(\area\) for
planar Lebesgue measure. The escaping set of \(\lambda e^z\) has zero
area for every \(\lambda\ne0\) by Eremenko and Lyubich
\cite[Theorem~7]{EL}. The same holds
for \(e^z+\kappa\), which is conjugate to \(e^\kappa e^z\) by a
translation. On the other hand, McMullen's construction for the sine
family gives positive area for \(I(f)\) when \(f(z)=\sin(\alpha z+\beta)\)
and \(\alpha\ne0\) \cite[proof of Theorem~1.1]{McM}.

Can points that escape ``slowly'' account for almost all of \(I(f)\)
and give it positive area? To distinguish rates of escape we use the
\textit{fast escaping set} \(A(f)\), introduced by Bergweiler and
Hinkkanen \cite[p.~566]{BH}. We use the equivalent definition of
Rippon and Stallard \cite[Sections~1--2]{RS}. Put
\(M(r)=\max_{|z|=r}|f(z)|\) and choose \(R>0\) such that \(M(r)>r\)
for \(r\ge R\). In terms of the iterates of \(M\),
\[
 A(f)=\{z\in\C:\text{for some integer }L\ge0,\
 |f^{n+L}(z)|\ge M^n(R)\text{ for all }n\ge0\}.
\]
The set is independent of \(R\) \cite[Section~2]{RS}. Since \(M^n(R)\to\infty\), we have
\(A(f)\subset I(f)\). In this paper, a point \textit{escapes slowly}
if it belongs to \(I(f)\setminus A(f)\). Rippon and Stallard's
\textit{slow escaping set} \(L(f)\) imposes a stronger condition
\cite[Section~1]{RSSlow}. It consists of those \(z\in I(f)\) for which
\(\limsup_{n\to\infty} n^{-1}\log|f^n(z)|<\infty\).

Both \(\lambda e^z\) and \(\sin(\alpha z+\beta)\) are finite
\textit{exponential sums}
\begin{equation}\label{eq:exponential-sum}
 f(z)=\sum_{k=1}^{N}a_k e^{b_kz},
 \qquad a_k,b_k\in\C\setminus\{0\},\quad b_j\ne b_k\quad(j\ne k).
\end{equation}
The \(b_k\) are called \textit{frequencies}. Sixsmith
\cite[Corollary~1.1]{Six} proved that \(A(f)\) has positive area
when the frequencies are the \(N\)-th roots of unity, \(N\ge3\).
He noted in Remark~1 that distinct arguments with all cyclic gaps
less than \(\pi\) suffice. Bergweiler and Chyzhykov
\cite[Theorem~1.3]{BC} obtained positive area for \(I(f)\) for gaps
at most \(\pi\), even with nonzero polynomial coefficients.
As they point out after Theorem~1.4, their proof gives positive area
for \(A(f)\) as well.

If a gap exceeds \(\pi\), all the frequencies lie in an open half-plane
bounded by a line through the origin. In a suitable sector each summand
\(a_ke^{b_kz}\) then tends to zero exponentially. Bergweiler
and Rempe asked the following question \cite[Question~9.17]{BR}.

\begin{question}
Suppose that \(f\) in \eqref{eq:exponential-sum} tends to zero in a
sector of positive opening. Does \(I(f)\) have zero area?
If not, does \(A(f)\) have zero area?
\end{question}

We answer the first question negatively and the second affirmatively.
In our example a whole domain escapes slowly, whereas the fast
escaping set has zero area for every sum satisfying the hypothesis.

To describe the domain, recall that the
\textit{Fatou set} \(F(f)\) consists of the points with a neighbourhood
on which the iterates form a normal family. Its complement is the
\textit{Julia set} \(J(f)\). Since \(\partial I(f)=\partial A(f)=J(f)\)
by Eremenko \cite{Ere} and Bergweiler and Hinkkanen
\cite[remark after Lemma~3]{BH}, a Fatou component meeting \(I(f)\) or \(A(f)\)
lies entirely in the corresponding set (see also \cite[Theorem~1.2(a)]{RS}).

A Fatou component \(U\) is a \textit{wandering domain} if the
components containing \(f^n(U)\), \(n\ge0\), are pairwise distinct.
We call it \textit{slowly escaping} if \(U\subset I(f)\setminus A(f)\).

The \textit{multiplier} of a cycle \(P\) of period \(p\) is the
common value of \((f^p)'(w)\) for \(w\in P\). The cycle is
\textit{attracting} if this multiplier has modulus less than one.
Its \textit{basin} consists of the points \(z\) for which
\(\dist(f^n(z),P)\to0\) and is a union of Fatou components
\cite[Theorems~3.1 and~3.2]{BR}.

\begin{theorem}\label{thm:main}
There is a sum \(f\) of the form \eqref{eq:exponential-sum} with
\(N=17\) such that \(f(z)\to0\) uniformly as \(|z|\to\infty\) in
\(2\pi/3\le\arg z\le\pi\). It has an attracting cycle of period three
and a slowly escaping wandering domain \(W\). For every \(n\ge0\),
the Fatou component containing \(f^n(W)\) is a bounded strictly
convex Jordan domain with \(C^\infty\) boundary.
In particular, \(\area(I(f)\setminus A(f))>0\).
\end{theorem}

The function \(G(z)=z+\sin z+2\pi\) is conjugate by translation
through \(\pi\) to Baker's example \(z-\sin z+2\pi\)
\cite[Example~5.3]{Baker84}. Rippon and Stallard showed that every
Fatou component of \(G\) is a bounded wandering domain whose closure
lies in \(L(G)\) \cite[Example~4]{RSSlow}. Here \(G((2n+1)\pi)=(2n+3)\pi\),
and the components containing these critical points are successive
translates by \(2\pi\).

Our orbit returns to the vicinity of the positive real axis every
three steps. We choose disks \(D_j\) about simple critical points \(c_j\)
so that \(f^3(D_j)\subset D_{j+1}\). For \(z\in D_0\) we obtain
\[
 |f^{3j}(z)|=O(g^j),\qquad \log|f^{3j+1}(z)|\ge c g^j
\]
where \(g=\sqrt2\), \(c>0\) and \(j\) is large. The first estimate excludes fast
escape. The second excludes eventual periodicity by Baker's
growth estimate \cite[Theorem~1]{Baker}. It also shows that
\(D_0\cap L(f)=\varnothing\), since \(g^j/(3j+1)\to\infty\).
By pulling back points of the Julia set, we will also determine
the shapes of the components containing these disks.

The construction alone gives no estimate for the area of \(A(f)\).
Recall that a \textit{Baker domain} is a Fatou component \(U\subset I(f)\) with
\(f^p(U)\subset U\) for some \(p\ge1\). By Wolff \cite[Lemma~4.3]{Wolff}, who attributes the result to
Zheng \cite[Corollary~6 and Remark~(J)]{Zheng}, every Fatou
component of a sum~\eqref{eq:exponential-sum} is simply connected.
This still allows a simply connected Baker domain.

\begin{theorem}\label{thm:zero-fast-area}
Let \(f\) be a sum of the form \eqref{eq:exponential-sum}. Then \(f\)
has no Baker domains. If \(f\) tends to zero in a sector of positive
opening, then \(\area(A(f))=0\), and every Fatou component meeting
\(I(f)\) is a slowly escaping wandering domain.
\end{theorem}

Thus almost every escaping point in Theorem~\ref{thm:main} escapes
slowly. For the two-term sum \(e^{-z}+e^{-iz}\), even \(I(f)\)
has zero area, as we show in the appendix.

Combining the area assertion with the result of Bergweiler and
Chyzhykov gives a geometric criterion that is often easier to check
than decay in a sector.
\begin{corollary}\label{cor:fast-escaping-hull}
For a sum \(f\) as in \eqref{eq:exponential-sum},
\[
 \area(A(f))=0\quad\Longleftrightarrow\quad
 0\notin K,\qquad K=\operatorname{conv}\{\overline{b_1},\ldots,\overline{b_N}\}.
\]
\end{corollary}
\begin{proof}
If \(0\notin K\), take \(p\in K\) nearest to \(0\) and set
\(e^{i\theta_*}=-p/|p|\) (Figure~\ref{fig:decay-sector-hull}).
For \(w=\overline{b_k}\), the function \(|p+s(w-p)|^2\) has its
minimum on \([0,1]\) at \(s=0\). Its right derivative gives
\[
 \Re(w\overline p)\ge |p|^2,\qquad
 \Re(b_ke^{i\theta_*})\le-|p|<0.
\]
By continuity these finitely many projections are uniformly negative
on a small sector, so Theorem~\ref{thm:zero-fast-area} applies.

If \(0\in K\), the largest projection is nonnegative in every direction.
Outside finitely many directions it is positive and attained only once,
so the dominant term gives
\(\lim_{r\to\infty}r^{-1}\log|f(re^{i\theta})|=\max_k\Re(b_ke^{i\theta})>0\).
Since \(f\) solves a linear differential equation with constant
coefficients, \(\area(A(f)\cap J(f))>0\) by Bergweiler and Chyzhykov
\cite[Theorem~1.3 and the discussion following Theorem~1.4]{BC}.
\end{proof}

\begin{figure}[!htbp]
\centering
\definecolor{decayhull}{HTML}{32588A}
\definecolor{decayhullfill}{HTML}{E6EEF9}
\definecolor{decayray}{HTML}{22796E}
\definecolor{decaysectorfill}{HTML}{E0F3EE}
\resizebox{.62\linewidth}{!}{%
\begin{tikzpicture}[x=1.55cm,y=1.55cm,font=\sffamily,text=black!82,
  line cap=round,line join=round,>=stealth]
  \coordinate (o) at (0,0);
  \coordinate (p) at (1.3,0);
  \fill[decaysectorfill] (o) -- (-4.4,1.35) -- (-4.4,-1.35) -- cycle;
  \draw[decayray!72,densely dashed,->] (o) -- (-4.4,1.35);
  \draw[decayray!72,densely dashed,->] (o) -- (-4.4,-1.35);
  \draw[decayray,line width=1.1pt,->] (o) -- (-4.1,0);
  \node[text=decayray,font=\sffamily\bfseries] at (-2.95,.35)
    {Common decay sector};
  \node[text=decayray] at (-2.55,-.32) {\(e^{i\theta_*}=-p/|p|\)};

  \filldraw[fill=decayhullfill,draw=decayhull,line width=.9pt]
    (1.3,-.79) -- (2.35,-1.27) -- (3.54,-.52) -- (3.62,.70)
    -- (2.62,1.42) -- (1.3,.93) -- cycle;
  \draw[decayhull!72,densely dashed] (1.3,-1.63) -- (1.3,1.67)
    node[above,text=decayhull,font=\sffamily\small] {Supporting line};
  \draw[black!82,line width=.75pt,->] (o) -- (p);
  \draw[decayhull!75,line width=.6pt] (1.12,0) -- (1.12,.18) -- (1.3,.18);
  \foreach \x/\y in {
    1.3/-.79,2.35/-1.27,3.54/-.52,3.62/.70,2.62/1.42,1.3/.93,
    1.3/.45,3.12/1.06,2.945/-.895,
    1.82/.58,2.47/.75,2.01/-.42,3.02/-.19}
    \fill[decayhull] (\x,\y) circle[radius=1.55pt];
  \node[text=decayhull,font=\sffamily\bfseries] at (2.48,.28)
    {Convex hull \(K\)};
  \node[right=2pt,text=decayhull] at (3.62,.70) {\(\overline{b_k}\)};
  \fill[black!82] (o) circle[radius=2pt] node[below=2pt] {\(0\)};
  \fill[black!82] (p) circle[radius=2pt] node[below left=1pt] {\(p\)};
\end{tikzpicture}%
}
\caption{Separation of the frequency hull from the origin.}
\label{fig:decay-sector-hull}
\end{figure}
\FloatBarrier

If the finite critical and asymptotic values of \(f\) form a bounded
set, then \(f\) belongs to the \textit{Eremenko--Lyubich class}
\(\mathcal B\). In this class \(I(f)\subset J(f)\), and \(I(f)\)
has zero area if \(f\) is bounded in a sector
\cite[Theorems~1 and~7]{EL}. Indeed, the sector gives a uniform
positive lower bound for the angular measure in their condition~(7.1).
Our example lies outside \(\mathcal B\), since the critical values
corresponding to the centres of \(D_j\) tend to infinity.

In our construction, \(f^3(c_j)\) comes exponentially close
to \(c_{j+1}\). Can we arrange that no critical orbit ever meets
another? We can in fact exclude all polynomial relations among
the orbit entries. For fixed parameters \(t,a\), let \(\Q(t,a)\)
be the field generated by \(t,a\) over the rationals. A family is
\textit{algebraically independent} over this field if no nonzero
polynomial with coefficients in the field vanishes on a finite
list of entries with distinct indices.

\begin{theorem}\label{thm:arithmetic}
There is a real analytic family of seventeen-term sums \(f_{t,a}\)
with the decay in Theorem~\ref{thm:main}, parametrised by
\[
 \mathcal P=(0,\infty)\times\bigl((2+\sqrt2)^2,12\bigr).
\]
Every nonempty open rectangle in \(\mathcal P\) contains a Cantor set
of positive Hausdorff dimension such that, for every parameter
\((t,a)\) in this set, the following hold.
\begin{enumerate}
\item The function \(f_{t,a}\) has a slowly escaping wandering domain.
Every domain in its forward orbit is bounded and strictly convex
with smooth boundary.
\item All critical points of \(f_{t,a}\) are simple. The numbers
\(f_{t,a}^{\,n}(c)\), indexed by the critical points \(c\) and integers
\(n\ge0\), are jointly algebraically independent over \(\Q(t,a)\).
\end{enumerate}
There is a nonempty open subset of \(\mathcal P\) such that for every
open rectangle in this subset we can also require an attracting
cycle of period three for every parameter in the Cantor set.
\end{theorem}

In particular, the parameters for which \(\area(I(f_{t,a}))>0\)
are dense in \(\mathcal P\).
Property (2) holds for almost every parameter in \(\mathcal P\).
The Cantor sets we construct for (1) have area zero. We show that (2)
holds outside a countable subset of each such set.

Including \(n=0\) rules out \(f^m(c)=c'\) for any two critical
points \(c,c'\), possibly equal, and any \(m\ge1\). Thus each orbit
visits the critical set at most once. Along the wandering orbit,
\(3n\) steps give a map of degree \(2^n\) with local degrees at
most two and full monodromy on the binary tree of preimages.

Each of our three-step returns has degree two. For a single
return, sending its critical point and critical value to zero in
the respective disks gives the map \(z\mapsto z^2\), up to rotation.
For two successive returns we need a single coordinate on the
intermediate domain. It would have to send both the first critical
value and the next critical point to zero. 

Evdoridou, Fagella, Geyer and
Pardo-Sim\'on \cite[Theorem~4.6]{EFGP} proved that two uniformly
hyperbolic sequences of Blaschke products with matching degrees
are quasiconformally equivalent on annuli near the unit circle.
For our returns the model there is \(z\mapsto z^2\). Can finitely many
maps suffice on the \emph{whole} disk if we allow
quasiconformal coordinates and group successive returns?

\Needspace{14\baselineskip}
Consider a sequence of proper holomorphic
maps \(F_j:U_j\to U_{j+1}\) of degree two between simply connected
hyperbolic plane domains, \(j\ge0\). Write \(c_j\) for the unique
critical point of \(F_j\) and \(d_U\) for hyperbolic distance in \(U\).
For \(i<m\) put \(F_{i,m}=F_{m-1}\circ\cdots\circ F_i\), and set
\begin{equation}\label{eq:critical-displacement}
 s_j=d_{U_{j+1}}\bigl(F_j(c_j),c_{j+1}\bigr).
\end{equation}

\begin{theorem}\label{thm:quadratic-returns}
Suppose that for some \(j_0<j_1<\cdots\) there are quasiconformal
homeomorphisms \(h_\ell:U_{j_\ell}\to\D\) such that each map
\begin{equation}\label{eq:finite-model}
 h_{\ell+1}\circ F_{j_\ell,j_{\ell+1}}\circ h_\ell^{-1}
\end{equation}
is a composition of members of a fixed finite family of proper
holomorphic self-maps of \(\D\) of degree at least two.
Then the nonzero \(s_j\) are bounded above and bounded away from zero.

In particular, if \(s_j\to0\), such a representation exists if and
only if \(F_j(c_j)=c_{j+1}\) for all sufficiently large \(j\).
In that case there are Riemann maps \(\phi_j:U_j\to\D\) for which
\(\phi_{j+1}(F_j(z))=\phi_j(z)^2\) for all large \(j\).
\end{theorem}

We impose no uniform bound on block lengths or dilatations.
Writing \(K(h)\) for the maximal dilatation of \(h\), we obtain
\(K(h_{\ell+1})\le K(h_\ell)\) from the conjugacy equations.

For the parameters of Theorem~\ref{thm:arithmetic}, the distances
in \eqref{eq:critical-displacement} tend to zero but never vanish
along the three-step returns. Thus these returns approach the
squaring map uniformly in suitable disk coordinates, yet admit no
such finite family on the whole disk.

The construction in Sections~\ref{sec:function}--\ref{sec:geometry}
is independent of the arithmetic argument in Section~\ref{sec:arithmetic},
as are Theorems~\ref{thm:quadratic-returns} and~\ref{thm:zero-fast-area}.

\subsection*{Use of AI and computational tools}
\begingroup\small
We used OpenAI Codex to explore the two-term example and to
develop the construction, starting with an interpolation scheme
with \(1{,}271{,}656\) terms. In successive exchanges we reduced
the number of terms to seventeen. With its help we developed
the arguments for parameter selection and algebraic independence. Codex also
helped us prepare the figures and formalise the mathematical
results in Lean. The Lean files contain proofs of the
statements of all numbered results, including the appendix.
The Lean archive, to be released separately, includes a table
matching these results to their formal statements and a note on the definitions used.
Some proofs differ from those given here. For instance, we
formalised the one-variable form of Ax's theorem, but used a
direct equicontinuity argument in place of Mori's theorem.
We used Claude and Codex for review and revision.
AI assistance was particularly substantial in Section~\ref{sec:arithmetic},
where we use Ax's theorem to establish the algebraic independence of
critical orbits. The author has not yet independently checked every
detail of this argument. A more detailed exposition is in preparation.
We owe readers
a proof they can check for themselves and those who posed the
question a clear account of our answer.\par
\endgroup

\subsection*{Independent work}
We came to Question~9.17 through the work of Bergweiler and
Chyzhykov~\cite{BC}, which the author read during a research visit
to Germany while revising a paper on the completely regular growth
of solutions of linear differential equations with exponential
polynomial coefficients.
Our draft of 17 November 2026 contained a proof that \(A(f)\)
has zero area. By 19 November we had combined it with the
seventeen-term example. On 27 December we learned of an independent
proof by C.~Perassi \cite[Theorem~B]{Perassi}, posted on 24 December.
Under additional hypotheses on the critical values, Perassi also
proved that \(I(f)\) has zero area.

\subsection*{Acknowledgements}
We thank Qing-Ye Yao for helpful discussions on transcendental number
theory and on questions related to Ax--Schanuel.
This work was supported by the China Scholarship Council
(CSC No.~202508440485).

\section{The exponential sum}\label{sec:function}
We use the two real parameters \((t,a)\in\mathcal P\).
At the points \(X_m=2\pi m/\tau\), \(m\in\mathbb Z\), for a suitable \(\tau>0\),
we want to vary the height of \(f_{t,a}(X_m)\) on the imaginary axis
without changing either of the first two derivatives. This leads
to three groups of terms.

\begin{enumerate}
\item \textit{The first derivative.}
Only the term \(-ie^z\), of frequency \(b_0=1\), contributes to \(f_{t,a}'(X_m)\).

\item \textit{The second derivative.}
We use two pairs of exponentials. Set
\[
 (b_1,b_2,b_3,b_4)
 =(2,2,2,2)+i\tau(\sqrt2,\,4-\sqrt2,\,5-\sqrt2,\,4+\sqrt2).
\]
Choose \(\tau>0\) so that \(|b_1b_4|=|b_2b_3|\). Squaring and
solving for \(\tau\) gives
\(\tau=2\sqrt{(26\sqrt2-25)/(610-412\sqrt2)}\approx1.312\).
Put \(A=-i\sqrt{b_1b_2b_3b_4}\), using the principal square root, and
\[
 w_1(z)=A\left(\frac{e^{b_4z}}{b_4}-\frac{e^{b_1z}}{b_1}\right),
 \qquad
 w_2(z)=4A\left(\frac{e^{b_2z}}{b_2}-\frac{e^{b_3z}}{b_3}\right).
\]
At \(z=X_m\) the two exponentials within each pair agree, so both
first derivatives vanish. With \(\alpha=\sqrt2-1\) we have
\[
 w_1(X_m)=-\frac{4i\tau A}{b_1b_4}e^{2X_m+2\pi i\alpha m},
 \qquad
 w_2(X_m)=\frac{4i\tau A}{b_2b_3}e^{2X_m-2\pi i\alpha m}.
\]
Since \(A^2=-b_1b_2b_3b_4\) and \(|A|=|b_1b_4|\), it follows that
\begin{equation}\label{eq:imaginary-pair-sum}
 w_2(X_m)=-\overline{w_1(X_m)},\qquad
 w_1(X_m)+w_2(X_m)=2i\Im w_1(X_m).
\end{equation}

\item \textit{The height.}
We want the last group to take the value \(it e^{aX_m}\) at \(X_m\)
and to vary very little nearby. For \(0\le k\le11\) put
\[
 b_{5+k}=a+5i\tau k,\qquad
 d_k(a)=\prod_{\substack{0\le\ell\le11\\\ell\ne k}}
 \frac{b_{5+\ell}}{b_{5+\ell}-b_{5+k}}.
\]
Evaluating the Lagrange interpolation formula at zero gives
\[
 \sum_{k=0}^{11}d_k(a)P(b_{5+k})=P(0)\qquad(\deg P\le11).
\]
Put \(G_a(z)=\sum_{k=0}^{11}d_k(a)e^{b_{5+k}z}\).
At \(X_m\) all twelve exponentials equal \(e^{aX_m}\).
Applying the identity to \(1,b,\ldots,b^{11}\) gives
\begin{equation}\label{eq:flat}
 G_a(X_m+h)=e^{aX_m}\sum_{k=0}^{11}d_k(a)e^{b_{5+k}h}
           =e^{aX_m}\bigl(1+O(|h|^{12})\bigr).
\end{equation}
Thus \(G_a(X_m)=e^{aX_m}\) and the first eleven derivatives vanish there.
\end{enumerate}

Our family is
\begin{equation}\label{eq:family}
 f_{t,a}(z)=-ie^z+w_1(z)+w_2(z)+itG_a(z).
\end{equation}
All \(d_k(a)\) are nonzero. Thus \(f=f_{t,a}\) has precisely seventeen
terms. We write
\begin{equation}\label{eq:frequency-expansion}
 f(z)=\sum_{b\in\Lambda} A_b e^{bz},\qquad
 \Lambda=\{b_0,\ldots,b_{16}\},\qquad A_{b_{5+k}}=itd_k(a).
\end{equation}

\begin{figure}[!t]
\centering
\resizebox{.99\linewidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.5pt,line join=round,>=stealth]
\definecolor{platetitle}{HTML}{183E47}\definecolor{plateblue}{HTML}{235D92}\definecolor{plategreen}{HTML}{157566}\definecolor{platefire}{HTML}{AE572E}\definecolor{platelight}{HTML}{D9E1E0}
\path[use as bounding box] (-.02,-.10) rectangle (15.86,5.46);
\begin{scope}[yshift=-10.38cm]
\node[anchor=west,font=\small\bfseries,text=platetitle] at (0.0200,15.4700) {(a) Frequencies and conjugate hull};
\begin{scope}[shift={(1.10cm,12.90cm)},x=.027cm,y=.027cm]
\draw[->,black!50] (-8,0) -- (42,0);
\draw[->,black!50] (0,-77) -- (0,79);
\foreach \height in {-60,-30,30,60} {
  \draw[black!38] (-2,\height) -- (0,\height);
  \node[anchor=east,font=\scriptsize] at (-3,\height) {\height};
}
\node[anchor=south east,font=\scriptsize] at (0,77) {$\Im b$};
\node[anchor=west,font=\scriptsize] at (42,0) {$\Re b$};
\path[draw=plategreen,fill=plategreen!20,line width=.75pt] (1,0) -- (11.8,0) -- (11.8,-72.1674803) -- (2,-7.1041846) -- cycle;
\path[draw=plateblue!65,fill=plateblue!6,line width=.55pt] (1,0) -- (11.8,0) -- (11.8,72.1674803) -- (2,7.1041846) -- cycle;
\fill[plateblue] (1,0) circle (.023cm);
\fill[plateblue] (2,1.8556405) circle (.014cm);
\fill[plateblue] (2,3.3929035) circle (.014cm);
\fill[plateblue] (2,4.7050395) circle (.014cm);
\fill[plateblue] (2,7.1041846) circle (.027cm);
\fill[plategreen] (2,-7.1041846) circle (.028cm);
\foreach \k in {0,...,11} {\fill[plateblue] (11.8,{6.56068003*\k}) circle (.028cm);}
\node[anchor=south west,font=\scriptsize,text=plateblue] at (11.8,72.1674803) {$b_{16}$};
\node[anchor=north west,font=\scriptsize,text=plategreen] at (11.8,-72.1674803) {$\overline{b_{16}}$};
\node[anchor=north east,font=\scriptsize] at (1,-1.6) {$1$};
\node[anchor=north west,font=\scriptsize] at (11.8,-1.6) {$a$};
\node[anchor=west,font=\scriptsize,text=plateblue] at (16,42) {$\{b_k\}$};
\node[anchor=west,font=\scriptsize,text=plategreen] at (16,-42) {$K$};
\end{scope}
\node[font=\scriptsize] at (4.22,14.76) {Near \(\overline{b_4}\)};
\begin{scope}[shift={(4.18cm,12.82cm)},x=3.65cm,y=3.65cm]
\path[fill=plategreen!14] (-0.0633429,.45) -- (0,0) -- (0.0587428,-.39) -- (.30,-.39) -- (.30,.45) -- cycle;
\draw[black!28,thin] (-.22,-.39) rectangle (.30,.45);
\draw[black!57,densely dashed,thin] (0.1215189,-.39) -- (-0.0041887,.45);
\draw[plategreen,line width=.85pt] (-0.0633429,.45) -- (0,0) -- (0.0587428,-.39);
\fill[plategreen] (0,0) circle (.055cm);
\node[anchor=east,font=\scriptsize,text=plategreen] at (-.025,.025) {$\overline{b_4}$};
\end{scope}
\draw[black!57,densely dashed,thin] (3.28,11.15) -- (3.63,11.15);
\node[anchor=west,font=\scriptsize] at (3.71,11.15) {Chord \([1,\overline{b_{16}}]\)};
\node[font=\scriptsize] at (4.25,10.83) {Interior angle \(\approx179.45^\circ\)};
\node[font=\scriptsize] at (6.7800,14.7700) {$\Re b=2$};
\node[font=\scriptsize,text=black!60] at (6.7800,14.5000) {Imaginary parts};
\draw[black!34] (6.1700,12.0500) -- (6.1700,14.1500);
\fill[plateblue] (6.1700,12.5066) circle (.047cm);
\node[anchor=west,font=\scriptsize] at (6.3100,12.5066) {$b_1$ (1.86)};
\fill[plateblue] (6.1700,12.9263) circle (.047cm);
\node[anchor=west,font=\scriptsize] at (6.3100,12.9263) {$b_2$ (3.39)};
\fill[plateblue] (6.1700,13.2845) circle (.047cm);
\node[anchor=west,font=\scriptsize] at (6.3100,13.2845) {$b_3$ (4.71)};
\fill[plateblue] (6.1700,13.9394) circle (.047cm);
\node[anchor=west,font=\scriptsize] at (6.3100,13.9394) {$b_4$ (7.10)};
\node[anchor=west,font=\small\bfseries,text=platetitle] at (8.0800,15.4700) {(b) Decay sector};
\path[fill=plategreen!19] (10.9700,12.9800) -- (10.9700,14.8100) arc[start angle=90,end angle=189.28617620,radius=1.83cm] -- cycle;
\draw[black!25,thin] (10.9700,12.9800) circle (1.83cm);
\draw[->,black!40] (8.5500,12.9800) -- (13.3100,12.9800);
\draw[->,black!40] (10.9700,10.9200) -- (10.9700,15.0000);
\draw[plategreen,line width=.85pt] (10.9700,12.9800) -- (10.9700,14.9564);
\draw[plategreen,line width=.85pt] (10.9700,12.9800) -- (9.0195,12.6611);
\draw[platefire,densely dashed,line width=.6pt] (11.1200,12.9800) -- (12.7854,12.9800);
\draw[platefire,densely dashed,line width=.6pt] (10.9700,13.1300) -- (10.9700,14.7954);
\draw[platefire,densely dashed,line width=.6pt] (10.8215,12.9591) -- (9.1724,12.7270);
\draw[platefire,densely dashed,line width=.6pt] (10.8217,12.9577) -- (9.1749,12.7096);
\node[anchor=west,text=plategreen,font=\scriptsize] at (11.0800,14.7600) {$90^\circ$};
\node[text=plategreen,font=\scriptsize] at (10.0600,13.3500) {decay sector};
\node[anchor=west,font=\scriptsize] at (13.0500,13.1400) {$0^\circ$};
\fill[platefire] (9.1724,12.7270) circle (.028cm);
\fill[platefire] (9.6000,12.7736) circle (.028cm);
\draw[platefire!75,thin] (8.7200,13.3600) -- (9.1724,12.7270);
\node[text=platefire,font=\scriptsize] at (8.6300,13.5100) {$\theta_1$};
\draw[platefire!75,thin] (9.7700,12.0100) -- (9.6000,12.7736);
\node[text=platefire,font=\scriptsize] at (9.8000,11.8500) {$\theta_2$};
\draw[plategreen,thin] (8.8300,12.0100) -- (9.0195,12.6611);
\node[text=plategreen,font=\scriptsize] at (8.7700,11.8500) {$\theta_0$};
\node[anchor=west,font=\scriptsize] at (13.4000,13.5300) {$\Re z$};
\node[anchor=south,font=\scriptsize] at (10.9700,15.0200) {$\Im z$};
\draw[platefire,densely dashed] (8.6500,10.6800) -- (9.1300,10.6800);
\node[anchor=west,font=\scriptsize] at (9.2700,10.6800) {Outward normals of \(K\)};
\end{scope}
\end{tikzpicture}%
}
\par\smallskip
\begin{minipage}{.99\linewidth}
{\small\textcolor[HTML]{183E47}{\textbf{(c) Outward normals and decay boundary}}}\par\smallskip
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l l l@{}}
\toprule
Angle & Exact expression and approximation & Geometric meaning\\
\midrule
\(\theta_1\) & \(\pi+\arctan\frac{1}{\Im b_4}\approx188.012^\circ\)
 & Outward normal to the edge \([b_0,\overline{b_4}]\)\\
\(\theta_2\) & \(\pi+\arctan\frac{a-2}{55\tau-\Im b_4}\approx188.566^\circ\)
 & Outward normal to the edge \([\overline{b_4},\overline{b_{16}}]\)\\
\(\theta_0\) & \(\pi+\arctan\frac{a}{55\tau}\approx189.286^\circ\)
 & Decay boundary perpendicular to \(\overline{b_{16}}\)\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{Frequency hull on equal scales, decay sector, and outward normals.}\label{fig:portrait}
\end{figure}

Figure~\ref{fig:portrait} shows the frequencies and their conjugate
hull \(K\) at \(a=11.8\). The chord from \(b_0\) to
\(b_{16}=a+55i\tau\) has height \(55\tau/(a-1)\) at \(\Re b=2\).
This lies between \(\Im b_3\) and \(\Im b_4\) throughout our parameter
range, so \(K\) has vertices \(1,a,\overline{b_{16}},\overline{b_4}\)
in that order. Since \(0\le\Im b/\Re b\le55\tau/a\), both coefficients in
\[
 b=\left(\Re b-\frac{a\,\Im b}{55\tau}\right)b_0
   +\frac{\Im b}{55\tau}\,b_{16},\qquad b\in\Lambda,
\]
are nonnegative. All projections \(\Re(bz)\) are negative exactly when
\(\Re z<0\) and \(\Re(b_{16}z)<0\). Their intersection is the shaded
sector \(\pi/2<\arg z<\theta_0\) in Figure~\ref{fig:portrait}(b). Thus \(f\) tends uniformly to zero on closed subsectors.

On \(2\pi/3\le\theta\le\pi\), we have \(\cos\theta\le-1/2\) and
\(\sin\theta\ge0\). Since \(\Re b\ge1\) and \(\Im b\ge0\), each
projection \(\Re(be^{i\theta})\) is at most \(-1/2\). Summing gives
\begin{equation}\label{eq:decay-sector}
 |f(re^{i\theta})|\le \Big(\sum_{b\in\Lambda}|A_b|\Big)e^{-r/2}
 \qquad (2\pi/3\le\theta\le\pi).
\end{equation}

The dashed rays in Figure~\ref{fig:portrait}(b) have the outward normal
directions \(0,\pi/2,\theta_1,\theta_2\) of \(K\). The localisation
of zeros near these directions goes back to P\'olya and Schwengeler
(see \cite[Section~2.2]{HITW}). Apply Dickson's theorem \cite[Theorem~1, pp.~14--15]{Dickson} to
\(f'\), which has the same frequencies as \(f\). Since the coefficients
are constant, the logarithmic shifts in his strips vanish. Thus every
sufficiently distant critical point lies in one of four strips of
bounded width along these rays.

\FloatBarrier

\section{An attracting cycle and a wandering domain}\label{sec:core}

We first find an open set of parameters for which the orbit of
zero is attracted to a three-cycle. Independently, we construct
a sequence of disks moving out along the positive real axis under
\(f^3\). We can start the second construction in any open rectangle
in \(\mathcal P\), in particular one where the three-cycle persists.

\subsection{An attracting cycle of period three}
Write \(D(p,r)\) for the open disk of centre \(p\) and radius \(r\).
The key observation is that \(f(0)\) is purely imaginary. Varying
its height lets us place \(f^2(0)\) well inside the decay sector.

\begin{lemma}\label{lem:trap}
Fix \(a_0\in((2+\sqrt2)^2,12)\). There are \(t_0,r>0\) and a closed rectangle
\(Q\subset\mathcal P\) with \((t_0,a_0)\) in its interior such that, for every
\((t,a)\in Q\), the disk \(D(0,r)\) lies in the basin of an attracting
cycle of \(f_{t,a}\) of least period three.
\end{lemma}
\begin{proof}
Fix \(a=a_0\) and write \(f=f_{t,a_0}\). By
\eqref{eq:imaginary-pair-sum} and \(G_{a_0}(0)=1\),
\[
 f(0)=i(t+\kappa),\qquad
 \kappa=2\Im w_1(0)-1 .
\]
Put \(B_0=id_0(a_0)=|B_0|e^{i\beta}\). Let \(t\to\infty\) through
the positive solutions of
\[
 \beta+a_0(t+\kappa)\equiv 3\pi/4\pmod{2\pi}.
\]
For \(|z|\le t^{-2}\) we have \(f(z)=i(t+\kappa)+O(t^{-1})\),
since the derivative on the unit disk is \(O(t)\). At \(f(z)\)
every term of positive imaginary frequency is exponentially small,
and the term of frequency \(1\) is bounded. Thus the only large
term in \eqref{eq:frequency-expansion} gives
\[
 f^2(z)=tB_0 e^{ia_0(t+\kappa)}+O(1)
       =t|B_0|e^{3\pi i/4}+O(1).
\]
In particular \(2\pi/3<\arg f^2(z)<\pi\) for large \(t\).
Since the sum of the coefficient moduli is \(O(t)\),
\eqref{eq:decay-sector} yields \(|f^3(z)|=O(te^{-ct})\)
for some \(c>0\), uniformly on the disk.

Fix one such \(t_0\) sufficiently large and put \(r=t_0^{-2}\).
By compactness and joint continuity in \(t,a,z\), the strict bounds
\[
 \max_{|z|\le r}|f_{t,a}^3(z)|<r/4,\qquad
 \min_{|z|\le r}|f_{t,a}(z)|>r
\]
at \((t_0,a_0)\) persist on a closed rectangle \(Q\) about this pair.
Cauchy's estimate gives \(|(f_{t,a}^3)'|\le1/2\) on \(|z|\le r/2\).
Thus \(f_{t,a}^3\) is a contraction of \(\overline D(0,r/2)\) into itself.
Its unique fixed point there attracts all of \(D(0,r)\) under \(f_{t,a}^3\).
The second inequality excludes period one, so the least period is three.
\end{proof}

The two rays of arguments \(\theta_1,\theta_2\) in
Figure~\ref{fig:portrait}(b) lie strictly inside the decay sector.
Consequently sufficiently distant critical points in the strips
along these rays have their values in \(D(0,r)\). Also, \(0\) is
an asymptotic value, since \(f(se^{i\theta_1})\to0\) as \(s\to\infty\).
By \eqref{eq:decay-sector} the basin contains a half-line
\((-\infty,-R]\). A \textit{spider's web} meets every half-line
\cite[Definition~1.2]{RS}, so neither \(J(f)\cap I(f)\) nor
\(J(f)\cap A(f)\) contains one.

\subsection{The critical points}

We now look for centres of the wandering disks. The construction
works in any closed rectangle \(Q\subset\mathcal P\) with nonempty
interior. For the attracting three-cycle we take \(Q\) inside the
rectangle of Lemma~\ref{lem:trap}.
All estimates below are uniform on \(Q\). We write \(X\asymp Y\)
if \(X=O(Y)\) and \(Y=O(X)\).

At \(x=X_m=2\pi m/\tau\) the function takes a purely imaginary value,
but \(x\) itself is never a critical point. Indeed, with
\(\alpha=\sqrt2-1\), the second derivative of \(w_1+w_2\) at \(x\) is
\(4i\tau A e^{2x}(e^{2\pi i\alpha m}-e^{-2\pi i\alpha m})\).
Putting \(D=-8\tau A\), we obtain from
\eqref{eq:imaginary-pair-sum}--\eqref{eq:family}
\begin{equation}\label{eq:lattice}
 \Re f(x)=0,\qquad f'(x)=-ie^x,\qquad
 f''(x)=-ie^x+D e^{2x}\sin(2\pi\alpha m).
\end{equation}
We want a critical point close to \(x\) whose value lies far to
the right of the imaginary axis. For the quadratic Taylor polynomial,
the critical point and critical value differ from \(x\) and \(f(x)\)
by \(-f'(x)/f''(x)\) and \(-f'(x)^2/(2f''(x))\), respectively.
A positive sine of order \(x^{-1/2}\) in \eqref{eq:lattice} thus
gives displacements of orders \(\sqrt x\,e^{-x}\) and \(\sqrt x\).

\begin{lemma}\label{core:centres}
There is a subsequence \(x_j=X_{m_j}=2\pi m_j/\tau\) such that,
with \(u_j=\sin(2\pi\alpha m_j)\),
\begin{equation}\label{core:sequence}
 x_j\sim C g^j\quad(C>0,\ g=\sqrt2),\qquad
 x_{j+1}/x_j\longrightarrow g,\qquad 0<u_j\asymp x_j^{-1/2}.
\end{equation}
For each \(j\) and each \((t,a)\in Q\) there is a simple critical point
\(c_j=c_j(t,a)\) with
\[
 |c_j-x_j|\asymp\sqrt{x_j}\,e^{-x_j},\qquad
 |f''(c_j)|\asymp e^{2x_j}/\sqrt{x_j}.
\]
Its value \(C_j=f(c_j)\) satisfies
\begin{equation}\label{core:value}
 \Re C_j\asymp\sqrt{x_j},\qquad \Im C_j\sim t e^{a x_j}.
\end{equation}
The partial derivatives of \(c_j\) and \(C_j-it e^{a x_j}\) with
respect to \(t\) and \(a\) are uniformly bounded.
\end{lemma}

\begin{proof}
First we choose \(m_j\) close to \(M=g^j\) so that \(\alpha m_j\)
exceeds an integer by a quantity of order \(M^{-1/2}\).
For this we use the solutions of Pell's equation \(p_n^2-2q_n^2=-1\) given by
\[
 (1+\sqrt2)^{2n+1}=p_n+q_n\sqrt2 .
\]
Replacing \(\sqrt2\) by \(-\sqrt2\) gives
\[
 \alpha q_n-(p_n-q_n)=q_n\sqrt2-p_n
     =(\sqrt2-1)^{2n+1}\asymp 1/q_n .
\]
Choosing a multiple \(\ell q_n\) close to \(M\) multiplies this error
by \(\ell\asymp M/q_n\). We therefore want
\(M/q_n^2\asymp M^{-1/2}\), or \(q_n\asymp M^{3/4}\).

Take the largest \(q_n\le M^{3/4}\). This has the required order
since \(q_{n+1}/q_n\to(1+\sqrt2)^2\). With
\(\ell=\lfloor M/q_n\rfloor\) and \(m_j=\ell q_n\), we have
\[
 0\le M-m_j<q_n=o(M),\qquad
 \alpha m_j-\ell(p_n-q_n)=\ell(q_n\sqrt2-p_n)\asymp M^{-1/2}.
\]
The latter difference is positive. By periodicity and
\(\sin v\sim v\) at zero, \(u_j\asymp M^{-1/2}\).
Since \(m_j\sim g^j\), this proves \eqref{core:sequence} after
omitting finitely many indices and renumbering.

Fix \(x=x_j\). Balancing the two leading terms in \(f'(x+h)\)
gives \(-ie^x+D u_j e^{2x}h=0\). We therefore set
\(h_j=ie^{-x}/(D u_j)\) and write \(z=x+s h_j\).
For \(|s|\le4\), \eqref{eq:lattice} and \eqref{eq:flat} give,
for some \(\delta>0\),
\begin{equation}\label{core:quadratic}
 f(x+s h_j)=f(x)+\frac{2s-s^2}{2D u_j}+O(e^{-\delta x}).
\end{equation}
The errors from the three groups of terms are, respectively,
\[
 O(e^x|h_j|^2),\qquad O(e^{2x}|h_j|^3),\qquad
 O(e^{(\Re a)x}|h_j|^{12})=O(x^6e^{(\Re a-12)x}).
\]
Here \(|h_j|\asymp\sqrt x\,e^{-x}\). All three errors decay
exponentially even on a fixed complex neighbourhood of \(Q\) chosen
so that \(t\) is bounded and \(\sup\Re a<12\). We may thus apply Cauchy's
estimates in both parameters even at points of \(\partial Q\).

On \(|s|\le3\), Cauchy's estimates also give an error
\(O(e^{-\delta x})\) after up to three differentiations in \(s\).
In particular,
\[
 h_j f'(x+s h_j)=\frac{1-s}{D u_j}+O(e^{-\delta x}).
\]
On \(|s-1|=1/2\) the first term has modulus \(1/(2|D|u_j)\).
By Rouch\'e's theorem the left-hand side has exactly one zero
\(s_j^*\) in this disk, counted with multiplicity. It satisfies
\(s_j^*=1+O(u_j e^{-\delta x})\). At the simple
critical point \(c_j=x+s_j^*h_j\), \eqref{core:quadratic} and its
second derivative give
\[
 f''(c_j)\sim D u_j e^{2x},\qquad
 C_j=f(x)+\frac{1}{2D u_j}+O(e^{-\delta x}).
\]
For the sign of \(\Re C_j\), note that both \(b_1b_4\) and \(b_2b_3\)
lie in the second quadrant, since the product of the imaginary parts
in each pair exceeds four. Their product lies in the lower half-plane.
Thus \(\Re A<0\) and \(\Re(1/D)>0\). As \(\Re f(x)=0\) and
\(f(x)=it e^{ax}+O(e^{2x})\), this proves \eqref{core:value}.

By simplicity and uniqueness, \(s_j^*\) depends holomorphically
on \(t,a\). Since \(f(x)-it e^{ax}=-ie^x+w_1(x)+w_2(x)\),
only the errors in the expansions of \(c_j\) and \(C_j-it e^{ax}\)
depend on the parameters. Cauchy's estimates give the derivative bounds.
\end{proof}

\subsection{Choosing the two parameters}\label{sec:disk-matching}

We seek a single pair \((t,a)\) for which \(f^3(c_j)\) is close
to \(c_{j+1}\) for all large \(j\). At \(C_j=f(c_j)\) the two terms
with real frequencies grow without bound, yet both have modulus
\(e^{o(x_j)}\) by \eqref{core:value}. Write
\(\widetilde f(z)=B e^{az}-ie^z\), where \(B=itd_0(a)\ne0\).
All other frequencies in \eqref{eq:frequency-expansion} have positive
imaginary parts, so for some \(C,\gamma>0\) and \(\ell=0,1,2\),
\begin{equation}\label{core:upper}
 |(f-\widetilde f)^{(\ell)}(z)|\le C\exp(C|\Re z|-\gamma\Im z)
 \qquad(\Im z\ge0).
\end{equation}
We work backwards from \(c_{j+1}\), seeking a preimage \(y\)
that we can reach by rotating the two summands of \(\widetilde f(C_j)\)
independently (Figure~\ref{fig:seventeen-transport}). We then vary
\(t,a\) to realise these rotations up to a small error.

\begin{lemma}\label{core:match}
Let \(x=x_j\) and \((t,a)\in Q\). For large \(j\) there is a solution
\(y\) of \(f(y)=c_{j+1}\) with
\[
 \Im y=|B|e^{a\Re C_j}+O(1),\qquad
 \Re y=a^{-1}\log|c_{j+1}/B|+o(1).
\]
There are real numbers \(p,q\) of modulus at most \(\pi\) such that
\begin{equation}\label{core:triangle}
 y=Be^{a C_j+iq}-ie^{C_j+ip}.
\end{equation}
\end{lemma}
\begin{proof}
The two vectors have lengths \(R=|B|e^{a\Re C_j}\) and
\(S=e^{\Re C_j}\). By \eqref{core:value}, \(\log R\asymp\sqrt x\),
\(S\to\infty\) and \(S/R\to0\). The triangle inequalities
\(R-S\le |y|\le R+S\) are necessary and sufficient for
\eqref{core:triangle}. The shorter vector thus allows a radial
error as large as \(S\). In particular it suffices to find a preimage
with \(|y|=R+O(1)\).

The solutions of \(Be^{ay_0}=c_{j+1}\) lie on the vertical line
\(\Re y_0=a^{-1}\log|c_{j+1}/B|\), spaced \(2\pi/a\) apart.
Choose one with \(\Im y_0=R+O(1)\). For bounded \(w\), \eqref{core:upper} gives
\[
 \frac{f(y_0+w)-c_{j+1}}{c_{j+1}}
 =e^{aw}-1+o(1),
\]
since \(|e^{y_0}|\asymp x^{1/a}=o(x)\).
Rouch\'e's theorem on arbitrarily small fixed circles about zero
gives a solution \(y=y_0+o(1)\) of \(f(y)=c_{j+1}\).
Since \(\Re y=O(\log x)\), we have
\(|y|-\Im y=O((\log x)^2/R)=o(1)\).
Hence \(|y|=R+O(1)\), as required.
\end{proof}

For irrational \(a\), the rotations in \eqref{core:triangle} are
\textit{character twists} in the sense of \cite[Section~2]{Li}.
Indeed, the rule \(m+na\mapsto e^{i(mp+nq)}\) defines a homomorphism
from \(\mathbb Z+\mathbb Z a\) to the unit circle. Multiplying each
summand of \(\widetilde f\) by the character at its frequency gives
the right side of \eqref{core:triangle} at \(C_j\).
For \(a=m/n\) a character would require \(e^{inq}=e^{imp}\).
We can treat both cases by varying \(a\) as well as \(t\).

\begin{figure}[H]
\centering
\resizebox{.99\linewidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,
  orbit/.style={->,draw=teal!70!black,line width=.85pt},
  point/.style={fill=teal!70!black}]
  \path[use as bounding box] (-.15,-.41) rectangle (15.22,3.81);
  \begin{scope}
    \node[anchor=west,font=\small\bfseries] at (-.05,3.57) {Three iterates of a return disk};
    \draw[->,black!38] (.00,.04) -- (7.00,.04)
      node[above left,font=\footnotesize,text=black!65] {\(\Re z\)};
    \draw[->,black!38] (.18,-.06) -- (.18,3.14)
      node[right,font=\footnotesize,text=black!65] {\(\Im z\)};
    \coordinate (c) at (4.06,.04);
    \coordinate (high) at (2.13,2.75);
    \coordinate (mid) at (1.03,1.25);
    \coordinate (next) at (5.64,.04);
    \coordinate (actual) at (5.565,.075);
    \draw[teal!65!black,fill=teal!8] (c) circle (.22);
    \draw[teal!65!black,fill=teal!8] (next) circle (.16);
    \draw[orbit] (c) to[out=112,in=325] (high);
    \draw[orbit] (high) to[out=179,in=100] (mid);
    \draw[white,line width=2.8pt] (mid) to[out=19,in=138] (actual);
    \draw[orbit] (mid) to[out=19,in=138] (actual);
    \fill[point] (c) circle (1.2pt);
    \fill[point] (high) circle (1.35pt);
    \fill[point] (mid) circle (1.35pt);
    \fill[point] (actual) circle (1.15pt);
    \draw[teal!70!black] (next) +(-.045,0)--+(.045,0)
                             (next) +(0,-.045)--+(0,.045);
    \node[below=3pt,font=\footnotesize] at (4.06,-.10) {\(D_j\)};
    \node[below=3pt,font=\footnotesize] at (5.64,-.16) {\(D_{j+1}\)};
    \node[anchor=west,font=\footnotesize] at (4.22,.25) {\(c_j\)};
    \node[anchor=west,font=\footnotesize] at (2.25,2.81)
      {\(C_j=f(c_j),\quad\Im C_j\asymp e^{ax_j}\)};
    \node[anchor=west,font=\footnotesize] at (1.30,1.79) {\(f^2(c_j)\)};
    \node[anchor=west,font=\footnotesize] at (.38,.70)
      {\(\Im f^2(c_j)\asymp e^{a\Re C_j}\)};
  \end{scope}
  \draw[black!18] (7.36,.03)--(7.36,3.60);
  \begin{scope}[xshift=7.80cm]
    \node[anchor=west,font=\small\bfseries] at (-.05,3.57) {Matching the two real-frequency terms};
    \coordinate (origin) at (.65,1.42);
    \coordinate (goal) at (5.00,1.42);
    \coordinate (tip) at (4.934,2.175);
    \draw[densely dashed,black!45] (4.976,.961) arc[start angle=-6,end angle=24,radius=4.35];
    \draw[densely dashed,black!45] (goal) circle (.758);
    \draw[->,black!55,line width=.65pt] (origin) -- (goal);
    \draw[orbit] (origin) -- (tip)
      node[pos=.48,sloped,above=1pt,text=teal!70!black] {\(B e^{aC_j+iq}\)};
    \draw[->,orange!75!black,line width=1.05pt] (tip) -- (goal);
    \node[anchor=west,font=\small,text=orange!70!black] at (5.10,2.25) {\(-i e^{C_j+ip}\)};
    \fill[black!65] (origin) circle (1.15pt);
    \node[below left=-1pt,font=\footnotesize] at (origin) {\(0\)};
    \fill[teal!70!black] (tip) circle (1.25pt);
    \fill[black!65] (goal) circle (1.25pt);
    \node[below left=1pt,font=\footnotesize] at (goal) {\(y\)};
    \node[anchor=west,font=\footnotesize] at (.56,.33)
      {\(S\to\infty,\ S/R\to0,\qquad \bigl||y|-R\bigr|=O(1)\).};
  \end{scope}
\end{tikzpicture}%
}
\caption{A three-step return and the triangle in the proof of Lemma~\ref{core:match}.}
\label{fig:seventeen-transport}
\end{figure}

\Needspace{9\baselineskip}
We now choose the radii of the disks. On \(|z-c_j|\le e^{-kx_j}\)
the quadratic term at \(c_j\) is
\(O(e^{-2(k-1)x_j})\). The next two steps amplify this variation by
at most \(e^{o(x_j)}\), while the next disk has radius
\(e^{-(kg+o(1))x_j}\). We therefore need \(kg<2(k-1)\).
Later changes of the parameters perturb the phases at step \(j\).
With bounded rotations, the size of this perturbation is at most
\(e^{-(a(g-1)+o(1))x_j}\). We want it to be smaller than the
quadratic error. Thus, with \(a_-=\min_Q a\), we seek
\[
 kg<2(k-1)<a_-(g-1).
\]
For \(1<g<2\) this is possible exactly when
\[
 a_->\frac{2g}{(2-g)(g-1)}.
\]
The right side has its minimum \((2+\sqrt2)^2\) at \(g=\sqrt2\).
This explains our choice of \(g\) and the lower endpoint of
\(\mathcal P\). We make no assertion of optimality for the family.

The strict inequalities allow us to add whole turns to the rotations.
Fix such a \(k\) and put \(b=2(k-1)\). Shrinking \(Q\) about
its centre if needed, we can take \(\xi>0\) so small that, with
\(a_+=\max_Q a\),
\begin{equation}\label{core:margins}
 kg<b<\min\{a_--\xi,\ (a_--\xi)g-a_+\}.
\end{equation}
Here \(b<a_-\) follows from \(g<2\).

\begin{lemma}\label{core:chain}
We can choose \((t,a)\in Q\) and \(\delta>0\) so that, for all large
\(j\), the disks \(D_j=D(c_j,e^{-kx_j})\) satisfy
\begin{equation}\label{core:inclusion}
 f^3(\overline D_j)\subset D(c_{j+1},e^{-kx_{j+1}-\delta x_j})
 \subset D_{j+1}.
\end{equation}
On \(\overline D_j\) the imaginary parts of \(f(z)\) and \(f^2(z)\)
are asymptotic to \(te^{ax_j}\) and \(|B|e^{a\Re C_j}\), respectively.
Also \(\Re f^2(c_j)=a^{-1}\log|c_{j+1}/B|+o(1)\).
\end{lemma}
\begin{proof}
Start at the centre of \(Q\) with \(j_0\) sufficiently large.
At step \(j\ge j_0\), take \(p,q,y\) from Lemma~\ref{core:match}
for the current pair \((t,a)\). Put \(x=x_j\) and \(I=\Im C_j\).
We want to add \(p\) to \(I\) and \(q\) to \(aI\), modulo \(2\pi\).
The two phases can vary independently near the current parameter,
since their Jacobian
with respect to \((t,a)\) is \(I\,\partial_t I\sim t e^{2ax}\)
by Lemma~\ref{core:centres}. To control the size of the parameter
changes we specify them explicitly.
We have the freedom to replace \(q\) by
\[
 q_\ell=q+2\pi\ell,\qquad
 0\le\ell<\lfloor e^{\xi x}\rfloor,\quad \ell\in\mathbb Z.
\]
Choose any such integer. Since \(I-te^{ax}\) has bounded parameter
derivatives, we prescribe the increment \(p\) in \(te^{ax}\) and solve
\(a'(I+p)=aI+q_\ell\). This gives the update
\begin{equation}\label{core:update}
 a'=\frac{aI+q_\ell}{I+p},\qquad t'=(te^{ax}+p)e^{-a'x}.
\end{equation}
By \eqref{core:value},
\[
 a'-a=\frac{q_\ell-ap}{I+p}=O(e^{-(a_--\xi)x}),\qquad
 t'-t=O(xe^{-(a_--\xi)x}).
\]
Continue with \((t',a')\) at step \(j+1\).
The uniform majorants \(Cx_j e^{-(a_--\xi)x_j}\) are summable.
Taking \(j_0\) large keeps every choice in the interior of \(Q\).
Write \((\widehat t,\widehat a)\) for the limit.

Fix step \(j\), keeping \(p,q_\ell,y\) fixed. Write \(x'=x_{j+1}\).
Since \(x_{j+1}/x_j\to g>1\), the tail after this step satisfies
\[
 |\widehat t-t'|+|\widehat a-a'|=O(x'e^{-(a_--\xi)x'}).
\]
Hence the change in the first phase due to later steps is bounded by
\[
 |\widehat t e^{\widehat a x}-t'e^{a'x}|
 \le Cxx'e^{a_+x-(a_--\xi)x'}=o(e^{-bx})
\]
by \eqref{core:margins}. The total changes in \(C_j-it e^{ax}\),
\(c_{j+1}\) and \(B\), including the present step, are
\(O(xe^{-(a_--\xi)x})\) by Lemma~\ref{core:centres}.
Since \(t'e^{a'x}=te^{ax}+p\), it follows that
\begin{equation}\label{core:angle-errors}
 \widehat C_j=C_j+ip+o(e^{-bx}),\qquad
 \widehat a\,\widehat C_j=aC_j+iq_\ell+o(e^{-bx}).
\end{equation}
For the second equality use \(a'(I+p)=aI+q_\ell\),
\(\Re C_j=O(\sqrt x)\) and \(|\widehat a-a'|I=o(e^{-bx})\).

It remains to pass from the centre to the whole disk.
On \(|z-\widehat c_j|\le e^{-kx}\), the derivative estimates in the
proof of Lemma~\ref{core:centres} give \(|\widehat f''|=O(e^{2x})\).
Since \(\widehat f'(\widehat c_j)=0\),
\[
 |\widehat f(z)-\widehat C_j|\le Ce^{2x-2kx}=Ce^{-bx}.
\]
By \eqref{core:angle-errors}, the terms
\(\widehat B e^{\widehat a\widehat f(z)}\) and \(-ie^{\widehat f(z)}\)
agree with the two vectors in \eqref{core:triangle} up to relative
errors of order \(e^{-bx}\), since \(e^{iq_\ell}=e^{iq}\).
Their lengths are at most \(e^{O(\sqrt x)}\).
Near \(C_j+ip\) and \(y\), the bound in \eqref{core:upper} is
\(o(e^{-Nx})\) for every \(N>0\), since both imaginary parts grow
faster than every power of \(x\). Hence
\[
 |\widehat f^2(z)-y|\le e^{-bx+O(\sqrt x)}.
\]
For the last step we compare \(\widehat f^3(z)\) first with
\(\widehat f(y)\) and then with \(f(y)=c_{j+1}\).
Since \(e^{a\Re y}\asymp x\) and \(|y|=e^{O(\sqrt x)}\),
we have \(|\widehat f'|=O(x)\) on \(D(y,1)\). At \(y\) the change
in \(Be^{ay}\) is \(O(x^2(1+|y|)e^{-(a_--\xi)x})=o(e^{-bx})\).
Together with the bound on \(|\widehat c_{j+1}-c_{j+1}|\) this gives
\[
 |\widehat f^3(z)-\widehat c_{j+1}|
 \le Cx|\widehat f^2(z)-y|+o(e^{-bx})
 \le e^{-bx+O(\sqrt x)} .
\]
Since \(kx_{j+1}/x\to kg<b\), this proves \eqref{core:inclusion}
for any fixed \(0<\delta<b-kg\).
The intermediate estimates follow from \eqref{core:value} and
Lemma~\ref{core:match}, since \(\widehat B=B+o(1)\) and
\(\widehat a\Re\widehat C_j=a\Re C_j+o(1)\).
\end{proof}

Fix this pair, drop the hats and relabel the first retained disk
as \(D_0\). By Lemma~\ref{core:chain} all three subsequences of
iterates escape uniformly on each \(D_j\). Let \(W_0\) be the Fatou
component containing \(D_0\) and \(W_m\) the one containing \(f^m(W_0)\).
Since \(f^{3j}(D_0)\subset D_j\subset F(f)\), we have \(D_j\subset W_{3j}\).

\begin{proposition}\label{prop:slow-wandering}
For the sum \(f\) chosen in Lemma~\ref{core:chain}, the Fatou component
\(W_0\) containing \(D_0\) is a slowly escaping wandering domain.
\end{proposition}

\begin{proof}
For \(z\in D_0\subset I(f)\), the inclusions \(f^{3j}(z)\in D_j\) give
\(|f^{3j}(z)|=O(g^j)\). Choose \(R>1\) large enough that \(M(r)\ge r^2\)
for \(r\ge R\). For any fixed lag \(L\), take \(n=3j-L\). Then
\(M^n(R)\ge R^{2^n}>|f^{n+L}(z)|\) for large \(j\).
Thus \(D_0\subset I(f)\setminus A(f)\). Since \(W_0\) misses
\(\partial I(f)=\partial A(f)=J(f)\), the same holds for \(W_0\).

If \(W_0\) were eventually periodic, Baker's theorem
\cite[Theorem~1]{Baker} would give \(\log|f^n(z)|=O(n)\)
for \(z\in D_0\). But Lemma~\ref{core:chain} gives
\(\log|f^{3j+1}(z)|\ge c\,g^j\) by \eqref{core:sequence} for some \(c>0\)
and all large \(j\). Hence \(W_0\) is a wandering domain contained in
\(I(f)\setminus A(f)\).
\end{proof}

So far we have followed a single sequence of choices in
\eqref{core:update}. Keeping all the choices gives a tree. Each
vertex represents a parameter pair and each child a choice of the
number of whole turns. Every infinite path gives a limiting parameter.
We use the separation between paths to estimate dimension and to
control intersections with real analytic zero sets.
Figure~\ref{fig:parameter-tree}(a) shows a few choices in one rectangle.
In (b) we repeat the construction in each new open subrectangle,
retaining the Cantor sets from the preceding stages.

\begin{figure}[H]
\centering
\definecolor{ink}{HTML}{19344B}
\definecolor{teal}{HTML}{007D79}
\definecolor{rust}{HTML}{C15412}
\definecolor{rulec}{HTML}{B4C2C9}
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,text=ink,>=Stealth,font=\small,
 line cap=round,line join=round]
\node[anchor=west] at (-.35,3.92) {\textbf{(a)}\quad One rectangle, enlarged};
\node[anchor=west] at (6.5,3.92) {\textbf{(b)}\quad Successive subdivisions in \(\mathcal P\)};
\draw[rulec] (6.28,-.73)--(6.28,4.12);
\draw[ink,->] (0,0)--(5.85,0) node[right] {\(a\)};
\draw[ink,->] (0,0)--(0,3.5) node[left=1.25pt] {\(t\)};
\draw[teal!70,densely dashed,domain=.42:5.36,samples=45]
 plot (\x,{.4+3.12*exp(-.4*\x)});
\node[teal,anchor=west] at (2.24,3.05) {\(t'e^{a'x_j}=te^{ax_j}+p\)};
\draw[teal!75,->] (3,2.81) to[bend right=14] (2.32,1.7);
\foreach \u in {0.84,2.89,4.94}{
 \pgfmathsetmacro{\v}{.4+3.12*exp(-.4*\u)}
 \draw[teal,fill=white,line width=.8pt] (\u,\v) circle(2.35pt);
 \foreach \i in {-1,1}{
   \pgfmathsetmacro{\a}{\u+.31*\i+.045}
   \pgfmathsetmacro{\t}{\v*exp(-.55*(\a-\u))+.065}
   \foreach \k in {-1,1}{
     \pgfmathsetmacro{\X}{\a+.069*\k}
     \pgfmathsetmacro{\Y}{\t*exp(-.85*(\X-\a))}
     \draw[rulec!84,densely dotted] (\X,.06)--(\X,\Y);
     \fill[rust] (\X,\Y) circle(1.45pt);
     \draw[rust,line width=1.3pt] (\X,-.055)--(\X,.055);
   }
 }
}
\node at (2.9,-.32) {Projection onto the \(a\)-axis};
\draw[teal,fill=white,line width=.75pt] (.20,-.79) circle(2.2pt);
\node[anchor=west,font=\footnotesize] at (.32,-.79) {First choices};
\fill[rust] (2.64,-.79) circle(1.45pt);
\node[anchor=west,font=\footnotesize] at (2.76,-.79) {Later choices};
\foreach \n/\dx/\lab in {1/6.86/1,2/9.63/5,4/12.4/21}{
 \begin{scope}[shift={(\dx,.65)}]
  \fill[teal!3] (0,0) rectangle (2.28,2.28);
  \foreach \i in {0,...,\n}{
    \draw[rulec,line width=.35pt] ({2.28*\i/\n},0)--++(0,2.28)
     (0,{2.28*\i/\n})--++(2.28,0);
  }
  \foreach \m in {1,2,4}{
  \ifnum\m>\n\relax\else
   \pgfmathtruncatemacro{\last}{\m-1}
   \foreach \i in {0,...,\last}{
    \foreach \k in {0,...,\last}{
     \foreach \b in {-.17,-.052,.052,.17}{
      \pgfmathsetmacro{\a}{\b*(.39+.1525*\m)}
      \pgfmathsetmacro{\r}{1.53-.13*\m}
      \coordinate (p) at ({2.28*(\i+.5+\a)/\m},{2.28*(\k+.5-.68*\a)/\m});
      \ifnum\m=\n\relax
        \fill[rust] (p) circle(\r pt);
      \else
        \draw[teal,fill=white,line width=.57pt] (p) circle(1.22pt);
      \fi
     }
    }
   }
  \fi}
  \node at (1.14,2.6) {\(\n\times\n\)};
  \node[font=\footnotesize] at (1.14,-.30) {\ifnum\lab=1 One set\else\ifnum\lab=5 \(1+4=5\) sets\else \(5+16=21\) sets\fi\fi};
 \end{scope}
}
\node at (10.74,-.32) {Each cluster represents one Cantor set.};
\draw[teal,fill=white,line width=.75pt] (7.79,-.79) circle(2.2pt);
\node[anchor=west,font=\footnotesize] at (7.91,-.79) {Previous stages};
\fill[rust] (11.04,-.79) circle(1.55pt);
\node[anchor=west,font=\footnotesize] at (11.16,-.79) {New clusters};
\end{tikzpicture}%
}
\caption{Parameter choices and the distribution of Cantor sets in \(\mathcal P\).}
\label{fig:parameter-tree}
\end{figure}

\begin{proposition}\label{prop:cantor}
In the interior of \(Q\) the construction gives a Cantor set \(E\)
of positive Hausdorff dimension. Every nonzero real analytic function
on a connected open subset of the parameter plane has only isolated
zeros on the part of \(E\) in its domain.
\end{proposition}
\begin{proof}
At each finite stage make one choice of \(p,q,y\) per vertex and
use every allowed \(\ell\) for its children. The limit depends
continuously on the sequence of digits by uniform convergence.
Suppose two sequences first differ at step \(j\), with digits
\(\ell\) and \(\ell'\). For their common parent put \(x=x_j\) and
\(I=\Im C_j\). By \eqref{core:update} the two new \(a\)-coordinates
differ by \(2\pi(\ell-\ell')/(I+p)\). For adjacent digits
the absolute separation is comparable to \(e^{-ax}\), whereas the remaining
changes are \(o(e^{-a_+x})\) by \eqref{core:margins}. Thus the
difference of the limiting \(a\)-coordinates is
\[
 (1+o(1))\frac{2\pi(\ell-\ell')}{I+p},
\]
uniformly in the subsequent choices. Taking the starting index
large gives an injection even after projection onto the \(a\)-axis.
By compactness the map from the product of the finite digit sets
onto \(E\) is a homeomorphism. Each set has at least two elements,
so \(E\) is a Cantor set.

Give the children of each vertex equal mass and let \(\mu\) be the
resulting probability measure on \(E\). Put \(\delta_j=e^{-(a_++1)x_j}\).
For large \(j\), a ball centred on \(E\) of radius
\(\delta_{j+1}\le r<\delta_j\) meets only sequences agreeing through step \(j\).
Its mass is at most
\[
 \lfloor e^{\xi x_j}\rfloor^{-1}\le 2e^{-\xi x_j}
 \le 2r^{\xi/(2(a_++1))},
\]
as \(x_{j+1}<2x_j\). Each member of a cover meeting \(E\) lies in a closed ball
centred on \(E\) of radius equal to its diameter. Summing the mass
bounds gives \(\dim_{\rm H} E\ge\xi/(2(a_++1))\).

Fix \((t_*,a_*)\in E\) and write \((u,v)=(t-t_*,a-a_*)\) for a
chord to another point of \(E\). At their first differing step the
children lie on the same curve \(t'=(te^{ax}+p)e^{-a'x}\), with
\(t,a\) here denoting the common parent. Its slope in the
\((a',t')\)-plane is \(-xt'\). The tail is negligible compared with
the separation just proved. As the second point tends to
\((t_*,a_*)\), the first differing index \(j\) tends to infinity.
The mean value theorem now gives
\begin{equation}\label{eq:chords}
 \frac{v}{u}\sim-\frac1{t_*x_j},\qquad
 |u|=O(x_j e^{-(a_--\xi)x_j}).
\end{equation}
If the function vanishes at \((t_*,a_*)\), let \(P_d\) be
its first nonzero homogeneous Taylor term there. Dividing by \(u^d\)
along the chord gives \(P_d(1,v/u)+O(|u|)\). The polynomial term
has modulus comparable to \(x_j^{-m}\), where \(m\) is the order of
\(P_d(1,s)\) at zero. It dominates the error. Thus no further zeros
on \(E\) can approach this point.
\end{proof}

\FloatBarrier

\section{Geometry of the wandering domains}\label{sec:geometry}

For general entire functions, Benini, Evdoridou, Fagella, Rippon and
Stallard \cite[Theorem~5.3]{BEFRS} prescribed the degrees of successive
maps between escaping wandering domains. Boc Thaler
\cite[Theorem~1]{BT} realised any bounded Jordan domain as an escaping
wandering domain. For analytic boundaries, Gl\"ucksam and Pardo-Sim\'on
\cite[Theorem~1.1]{GP} can also prescribe the order in \((0,1)\).

For unrestricted entire functions, all four conclusions below
can also be obtained from the construction of
Evdoridou, Mart\'i-Pete and Rempe
\cite[Theorems~1.1 and~1.5, Remark~1.4 and Corollary~7.3]{EMR}.
On \(D(4n,1)\) take \(z\mapsto4(n+1)+(z-4n)^{d_n}\) with degrees
\(2,1,1\) repeated. Approximating the identity in \(C^{n+2}\) with
errors tending to zero gives smooth convergence to circles and hence
eventual strict convexity. The conjugacy on the closed disks gives
\(|f^n(z)|=4n+O(1)\) for every boundary point of the initial domain,
so these points also escape slowly. Here we prove these properties
for every parameter constructed in Proposition~\ref{prop:cantor}.

The disks \(D_j\) give only a lower bound for the size of \(W_{3j}\).
For an upper bound we will find a Julia point near each centre.
This argument does not require an attracting cycle. When there is
such a cycle, the boundary of its full basin \(\mathcal A\) is
\(J(f)\). Indeed, \(\mathcal A\) is a union of Fatou components,
and on any disk disjoint from it all iterates omit \(\mathcal A\)
and hence form a normal family by Montel's theorem.

\Needspace{14\baselineskip}
\begin{theorem}\label{thm:geometry}
For the wandering domains of Proposition~\ref{prop:slow-wandering}
there is an integer \(J\) such that the following hold.
\begin{enumerate}
\item Each \(W_m\), \(m\ge3J\), is a bounded strictly convex Jordan
domain with \(C^\infty\) boundary.
\item For \(j\ge J\) the maps
\[
 W_{3j}\xrightarrow{\ f\ }W_{3j+1}\xrightarrow{\ f\ }W_{3j+2}
       \xrightarrow{\ f\ }W_{3j+3}
\]
are proper of degrees \(2,1,1\), respectively.
\item There are similarities \(S_m\) such that the boundaries of
\(S_m^{-1}(W_m)\) admit parametrizations converging to
\(\theta\mapsto e^{i\theta}\) in every \(C^k\) norm as \(m\to\infty\).
\item \(\partial W_m\subset J(f)\cap(I(f)\setminus A(f))\)
for every \(m\ge3J\).
\end{enumerate}
\end{theorem}

Part~(4) asserts slow escape at \emph{every} boundary point.
Write \(F=f^3\), \(C_j=f(c_j)\), \(Y_j=f(C_j)\) and
\[
 \rho_j=\dist(c_j,J(f))=\dist(c_j,\partial W_{3j}).
\]
Thus \(\rho_j\) is the radius of the largest disk about \(c_j\)
contained in \(W_{3j}\). Taking it as unit length places a Julia point
on the unit circle at every return. We shall use these points to
identify the entire boundary. First we show that in these coordinates
the return maps approach \(q\mapsto q^2\) up to rotations.

\begin{lemma}\label{geom:scale}
There are \(\sigma_j\) of modulus \(\rho_j\) such that, for
\(T_j(q)=c_j+\sigma_j q\) and some \(\delta>0\),
\begin{equation}\label{geom:normal}
 P_j(q):=T_{j+1}^{-1} F(T_j(q))=q^2+O(e^{-\delta x_j})
 \qquad (|q|\le2).
\end{equation}
\end{lemma}
\begin{proof}
We first bound \(\rho_j\) from both sides. Put \(x=x_j\).
The disk \(D_j\) lies in \(W_{3j}\). Recall that
\(h_j=ie^{-x}/(D u_j)\). Choose \(w\in J(f)\) of sufficiently
large modulus and keep it fixed. Such points exist by Picard's
theorem and complete invariance of the infinite Julia set.
As in Lemma~\ref{core:match}, take \(Be^{ay_0}=w\) with
\(\Im y_0=\Im f(x)+O(1)\). On \(|v|=\pi/a\) we have
\[
 f(y_0+v)-w=w(e^{av}-1)+O(|w|^{1/a})+o(1)
 \qquad(j\to\infty).
\]
Here the last term comes from \eqref{core:upper}. Since
\(|e^{av}-1|\) is bounded away from zero on this circle, Rouch\'e's
theorem gives \(f(y_j)=w\) with \(y_j=f(x)+O(1)\).
On \(|s|=1/2\) the term \((2s-s^2)/(2D u_j)\) in
\eqref{core:quadratic} tends to infinity in modulus uniformly.
Applying Rouch\'e's theorem again gives \(p_j=x+s h_j\), \(|s|<1/2\),
with \(f(p_j)=y_j\). Thus \(p_j\in J(f)\), and

\begin{equation}\label{geom:size}
 e^{-kx}\le\rho_j\le |p_j-c_j|=O(\sqrt{x}\,e^{-x}).
\end{equation}

We next estimate the three factors in the quadratic coefficient of
\(F\). By \eqref{core:value} and Lemma~\ref{core:chain},
\(\Re C_j\asymp\sqrt x\) and \(e^{a\Re Y_j}\sim|c_{j+1}/B|\asymp x\).
Both imaginary parts grow faster than every power of \(x\). Thus
\eqref{core:upper} shows that \(Be^{az}\) dominates on the unit
disks about \(C_j\) and \(Y_j\), also after one or two differentiations.
In particular,
\begin{equation}\label{geom:intermediate}
 |f'(C_j)|\asymp e^{a\Re C_j},\quad |f'(Y_j)|\asymp x,\quad
 \sup_{D(p,1)}|f''|=O(|f'(p)|)\quad (p=C_j,Y_j).
\end{equation}

By Lemma~\ref{core:centres}, \(f'(c_j)=0\) and
\(|f''(c_j)|\asymp e^{2x}/\sqrt x\). For \(|h|\le e^{-3x/2}\),
differentiating \eqref{core:quadratic} three times with respect to
\(s\) gives \(f'''(c_j+h)=O(e^{3x})\). Hence
\[
 f(c_j+h)-C_j=\tfrac12 f''(c_j)h^2\bigl(1+O(\sqrt x\,e^{-x/2})\bigr).
\]
In particular, \(|f(c_j+h)-C_j|=O(e^{-x}/\sqrt x)\).
At \(p=C_j,Y_j\), Taylor's formula and \eqref{geom:intermediate} give
\(f(p+v)-f(p)=f'(p)v(1+O(|v|))\) for \(|v|\le1\).
Applying this first at \(C_j\) gives
\(|f^2(c_j+h)-Y_j|\le e^{-x+O(\sqrt x)}\), so we may apply it
again at \(Y_j\). We obtain, for some \(\delta>0\),
\[
 F(c_j+h)-F(c_j)=\Lambda_j h^2(1+O(e^{-\delta x})),\qquad
 \Lambda_j=\tfrac12 f''(c_j) f'(C_j) f'(Y_j).
\]

The quadratic term suggests the radius \(r_j\) determined by
\(|\Lambda_j|r_j^2=\rho_{j+1}\). This lies within the range of our
expansion. Indeed, \(\log|\Lambda_j|=2x+O(\sqrt x)\), so by
\eqref{geom:size} and \(x_{j+1}/x\to g\),
\(\log r_j\le-(x_{j+1}+2x)/2+O(\sqrt x)=-(1+g/2+o(1))x\).
Thus \(2r_j<e^{-3x/2}\). Also, \eqref{core:inclusion} and
\eqref{geom:size} give \(|F(c_j)-c_{j+1}|\le e^{-\delta x}\rho_{j+1}\).
Decreasing \(\delta\) if necessary, we obtain
\[
 \frac{F(c_j+r_j q)-c_{j+1}}{\rho_{j+1}}
 =\frac{\Lambda_j}{|\Lambda_j|}q^2+O(e^{-\delta x})
 \qquad (|q|\le2).
\]

\Needspace{6\baselineskip}
To compare \(r_j\) with \(\rho_j\), use complete invariance of
\(J(f)\) in both directions. A Julia point nearest to \(c_{j+1}\)
has modulus one in the target coordinates. Rouch\'e's theorem on
\(|q|=2\) gives a preimage with \(|q|<2\), and the last display gives
\(|q|=1+O(e^{-\delta x})\). This preimage is a Julia point, so
\(\rho_j/r_j\le1+O(e^{-\delta x})\).

Conversely, a Julia point nearest to \(c_j\) now lies within \(2r_j\)
of \(c_j\). Its image has distance at least \(\rho_{j+1}\) from \(c_{j+1}\),
so \(1\le(\rho_j/r_j)^2+O(e^{-\delta x})\). Thus
\(\rho_j/r_j=1+O(e^{-\delta x})\) and \(2\rho_j<e^{-3x/2}\).
Choose \(|\sigma_j|=\rho_j\) with
\(\arg\sigma_{j+1}=2\arg\sigma_j+\arg\Lambda_j\).
Then \(\Lambda_j\sigma_j^2/\sigma_{j+1}
=|\Lambda_j|\rho_j^2/\rho_{j+1}=1+O(e^{-\delta x})\), proving
\eqref{geom:normal}.
\end{proof}

\begin{remark}
We can now read off the size of the domains at the returns. Put
\(l_j=-\log\rho_j\). Since \(\rho_j/r_j\to1\) and
\(\log|\Lambda_j|=2x_j+O(\sqrt{x_j})\), we have
\[
 l_j=x_j+\tfrac12 l_{j+1}+O(\sqrt{x_j}),\qquad
 \lim_{j\to\infty}\frac{l_j}{x_j}
     =\frac{2}{2-g}=2+\sqrt2 .
\]
Indeed \(l_j/x_j\) is bounded by \eqref{geom:size}, and its upper
and lower limits both satisfy \(L=1+gL/2\).
\end{remark}

\begin{proposition}\label{geom:curve}
For all large \(j\), the conclusions of Theorem~\ref{thm:geometry}
concerning the shape and boundary hold for \(W_{3j}\) with
\(S_{3j}=T_j\). The map \(F:W_{3j}\to W_{3j+3}\) is proper of degree two.
\end{proposition}
\begin{proof}
We pull the unit circle back from later returns. In logarithmic
coordinates the circle becomes the imaginary axis and squaring
becomes \(z\mapsto2z\), with a single inverse along the whole axis.
Fix \(0<b<1/10\). By \eqref{geom:normal}, \(P_j\) lifts to
\[
 \mathcal P_j(z)=2z+e_j(z),\qquad
 e_j(z)=\log\bigl(P_j(e^z)e^{-2z}\bigr),
\]
where the logarithm is taken near \(1\), with \(\log 1=0\).
On \(|\Re z|\le 3b\), Cauchy's estimate on a slightly wider strip
gives \(|e_j|+|e'_j|=O(e^{-\delta x_j})\). For \(|\Re v|<2b\)
the map \(z\mapsto(v-e_j(z))/2\) contracts the closed strip
\(|\Re z|\le2b\) into itself. Its fixed point defines a holomorphic
inverse \(\mathcal L_j(v)\) of \(\mathcal P_j\), with
\[
 |\mathcal L_j'(v)|\le2/3,\qquad \mathcal L_j(v)=v/2+O(e^{-\delta x_j}),\qquad
 \mathcal L_j(v+4\pi i)=\mathcal L_j(v)+2\pi i .
\]

To compensate for \(n\) successive halvings of the angle, start
at \(i2^n\theta\) and put
\[
 \zeta_{j,0}(\theta)=i\theta,\qquad
 \zeta_{j,n}(\theta)=\mathcal L_j\circ\cdots\circ\mathcal L_{j+n-1}(i2^n\theta).
\]
For \(|\Im\theta|<b2^{-n-1}\), the extra inverse in \(\zeta_{j,n+1}\)
satisfies \(\mathcal L_{j+n}(i2^{n+1}\theta)=i2^n\theta+O(e^{-\delta x_{j+n}})\).
The remaining \(n\) inverses contract the error by a factor of at most
\((2/3)^n\). Each differentiation in \(\theta\) costs a factor \(O(2^n)\)
by Cauchy's estimate on this strip. Thus, for every \(m\ge0\),
\[
 \sup_{\theta\in\mathbb R}
 |(\zeta_{j,n+1}-\zeta_{j,n})^{(m)}(\theta)|
 \le C_m 2^{mn}(2/3)^n e^{-\delta x_{j+n}} .
\]
By \eqref{core:sequence}, \(x_{j+n}\asymp g^n x_j\).
Thus the last factor decays faster than any geometric sequence in
\(n\). For each \(m\) the sum of the bounds tends to zero as
\(j\to\infty\). It follows that \(\zeta_j=\lim_{n\to\infty}\zeta_{j,n}\)
exists and \(\zeta_j(\theta)-i\theta\to0\) in every \(C^m\) norm.

The translation rule for the inverses gives
\(\zeta_j(\theta+2\pi)=\zeta_j(\theta)+2\pi i\). Applying \(\mathcal P_j\)
cancels the outermost inverse, so
\(\mathcal P_j(\zeta_j(\theta))=\zeta_{j+1}(2\theta)\).
Thus the curves \(\gamma_j=\exp \zeta_j\) are \(2\pi\)-periodic,
converge smoothly to \(\theta\mapsto e^{i\theta}\) and satisfy
\[
 P_j(\gamma_j(\theta))=\gamma_{j+1}(2\theta).
\]
For large \(j\), \(C^2\) convergence gives a strictly increasing
polar angle and positive signed curvature. The curve is therefore
a strictly convex Jordan curve winding once about zero.

Let \(V_j\) be the bounded interior of \(\gamma_j\).
The image curve traverses \(\partial V_{j+1}\) twice.
By the argument principle each point of \(V_{j+1}\) has two preimages
in \(V_j\), counted with multiplicity, and each point outside
\(\overline V_{j+1}\) has none. Openness excludes images on
\(\partial V_{j+1}\) from \(P_j(V_j)\). Since the boundaries map
to one another, \(P_j:V_j\to V_{j+1}\) is proper.

Returning to the original plane, we have, for \(\ell\ge j\),
\[
 F^{\ell-j}\bigl(T_j(\overline V_j)\bigr)
 =T_\ell(\overline V_\ell)\subset D(c_\ell,2\rho_\ell).
\]
Since \(2\rho_\ell<e^{-3x_\ell/2}\), the proof of Lemma~\ref{geom:scale}
gives \(f=C_\ell+o(1)\) and \(f^2=Y_\ell+o(1)\) uniformly on this disk.
Thus all three subsequences escape uniformly on \(T_j(\overline V_j)\).
At the returns the moduli are \(O(g^\ell)\), so every point of this
closed set escapes slowly as in Proposition~\ref{prop:slow-wandering}.
In particular \(T_j(V_j)\subset W_{3j}\), since \(c_j\in T_j(V_j)\).

\Needspace{10\baselineskip}
To prove equality it suffices to place the boundary in \(J(f)\).
The interior will then be both open and closed relative to \(W_{3j}\).
Fix \(\theta\). After \(n\) returns, the logarithmic coordinate
\(\zeta_j(\theta)\) becomes \(\zeta_{j+n}(2^n\theta)\). By the definition
of \(\rho_{j+n}\) the unit circle meets \(T_{j+n}^{-1}(J(f))\).
Choose a logarithm of such a point with imaginary part within \(\pi\)
of \(\Im \zeta_{j+n}(2^n\theta)\). The two logarithmic coordinates
are at distance at most \(b+\pi\) for large \(j\).

Pull both back by the same \(n\) inverse lifts. One returns to
\(\zeta_j(\theta)\), and the other lies within \((b+\pi)(2/3)^n\) of it.
Its exponential belongs to \(T_j^{-1}(J(f))\) by complete invariance.
Letting \(n\to\infty\) gives \(T_j(\gamma_j(\theta))\in J(f)\).
This proves \(T_j(V_j)=W_{3j}\) and the boundary assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:geometry}]
It remains to identify the two components between successive
returns. We pull \(W_{3j+3}\) back twice, choosing coordinates
so that both intermediate maps have derivative one at the origin.
Set \(S_{3j}=T_j\) and
\[
 S_{3j+2}(q)=Y_j+\frac{\sigma_{j+1}}{f'(Y_j)}q,\qquad
 S_{3j+1}(q)=C_j+\frac{\sigma_{j+1}}{f'(Y_j)f'(C_j)}q .
\]
For \(m=3j+1,3j+2\), \eqref{geom:intermediate} and Taylor's formula give
\[
 S_{m+1}^{-1} f S_m(q)=q+o(1)\qquad(|q|\le2).
\]
Indeed both scales tend to zero and the only possibly nonzero constant term,
\((F(c_j)-c_{j+1})/\sigma_{j+1}\), tends to zero by
\eqref{core:inclusion} and \eqref{geom:size}.
For each target of modulus less than \(3/2\), Rouch\'e's theorem
on \(|q|=2\) gives exactly one preimage inside, counted with
multiplicity. The resulting inverse branches on \(D(0,3/2)\)
converge to the identity, with all derivatives on compact subsets.

For large \(j\) we have \(\overline V_{j+1}\subset D(0,5/4)\).
Pull this set back first by the inverse for \(m=3j+2\). The result
lies in \(D(0,4/3)\), so we can pull it back once more using the
inverse for \(m=3j+1\). The first interior contains zero because
\(S_{3j+3}^{-1}fS_{3j+2}(0)=P_j(0)\in V_{j+1}\).
The second does too, since \(f(C_j)=Y_j\).

In the original plane the two domains contain \(Y_j\) and \(C_j\),
respectively. By complete invariance they lie in \(F(f)\)
and their boundaries in \(J(f)\). Hence they are precisely
\(W_{3j+2}\) and \(W_{3j+1}\). Since the inverse branches
converge smoothly to the identity, the boundary parametrizations
converge smoothly to the unit circle. This gives strict convexity
for large \(j\).

The boundaries of these two domains map under \(f\) and \(f^2\),
respectively, into \(\partial W_{3j+3}\). Part~(4) follows by complete
invariance of \(J(f)\) and \(I(f)\setminus A(f)\).
Finally, the two maps just inverted are conformal isomorphisms.
Composing the proper map in Proposition~\ref{geom:curve} with their
inverses shows that \(f:W_{3j}\to W_{3j+1}\) is proper of degree two.
\end{proof}

\Needspace{6\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take the sum of Lemma~\ref{core:chain} with parameters in the
rectangle of Lemma~\ref{lem:trap}. It has seventeen terms, satisfies
\eqref{eq:decay-sector} and has an attracting three-cycle.
Set \(W=W_{3J}\) as in Theorem~\ref{thm:geometry}.
Proposition~\ref{prop:slow-wandering} applied from \(D_J\) onwards
gives slow escape and wandering. Since \(D_J\subset W\), the area is positive.
\end{proof}

\FloatBarrier

\section{Independence of the critical orbits}\label{sec:arithmetic}

Theorem~\ref{thm:geometry} gives the degrees of the returns but
leaves open whether \(f^3(c_j)\) can equal \(c_{j+1}\).
The Cantor set \(E\) of Proposition~\ref{prop:cantor} has zero
area by Fubini's theorem, since its projection onto the \(a\)-axis
is injective. Thus an almost-everywhere result in parameter space
would not suffice. We shall confine the exceptional parameters to
countably many real analytic zero sets, each meeting \(E\) in at
most countably many points.

\subsection{The critical equation}
Fix an irrational \(a\) in our interval and let \(t\) vary in a
complex disk. Write \(f_t=H+itG_a\), where \(H=-ie^z+w_1+w_2\)
as in \eqref{eq:family}. A \textit{critical branch} is a holomorphic
function \(c(t)\) satisfying \(f_t'(c(t))=0\). The prime denotes
differentiation in \(z\).

The seventeen frequencies in \eqref{eq:frequency-expansion} generate
the \textit{free abelian group}
\[
 \Gamma_0=\mathbb Z\oplus i\tau\mathbb Z
       \oplus i\tau\sqrt2\,\mathbb Z\oplus a\mathbb Z
       \cong\mathbb Z^4.
\]
Indeed, \(1\) and \(a\) are frequencies, \(b_3-b_2=i\tau\) and
\(b_1-2=i\tau\sqrt2\). Conversely, every frequency is an integer
combination of \(\beta=(1,i\tau,i\tau\sqrt2,a)\), uniquely so by
the irrationality of \(a\) and \(\sqrt2\).

A \textit{character} is a homomorphism
\(\Gamma_0\to\C^*=\C\setminus\{0\}\) from addition to multiplication.
Its values on the four generators can be chosen freely, so the
characters form the \textit{algebraic torus} \((\C^*)^4\)
\cite[Sections~2.1--2.2]{Li}. In particular, the character
\(b\mapsto e^{bz}\) has coordinates
\[
 (X,Y,U,Z)=(e^z,e^{i\tau z},e^{i\tau\sqrt2 z},e^{az}).
\]
For example, \(e^{b_2z}=X^2Y^4U^{-1}\). Allowing integer powers,
including negative ones, we can thus write our sums as
\textit{Laurent polynomials}. In these coordinates
\begin{equation}\label{eq:critical-laurent}
 \begin{aligned}
 H&=-iX+X^2 V(Y,U),& G_a&=Z L(Y),\\
 H'&=-iX+X^2 V_1(Y,U),& G_a'&=Z L_1(Y).
 \end{aligned}
\end{equation}
Here \(V\) represents the four terms of \(w_1+w_2\) after removing
\(X^2\), and \(L(Y)=\sum_{k=0}^{11}d_k(a)Y^{5k}\), so \(L(1)=1\).
Multiplying each coefficient by its frequency gives \(V_1,L_1\).
In particular, \(V_1=A((Y^4-1)U+4(Y^4-Y^5)U^{-1})\).
By \eqref{eq:flat}, \(L_1\) is a nonzero constant times
\((Y^5-1)^{11}\). Indeed, it has degree eleven in \(Y^5\)
and vanishes to order eleven at \(Y^5=1\).

\begin{remark}
The same coordinates describe the triangle in \eqref{core:triangle}.
Give the term of frequency \(b\) weight \(-\Re(b\zeta)\).
We allow arbitrary real weights and call the sum of the terms of
least weight the \textit{initial form} (cf.\ \cite[Section~5]{Maclagan}). For \(\zeta\ne0\) it has more than one
term precisely on the four rays in Figure~\ref{fig:portrait}(b),
where the supporting face of \(K\) is an edge. For \(\zeta=i\)
it is \(BZ-iX\), the two terms used in Lemma~\ref{core:match}.
Their possible lengths \(R,S\) for a prescribed sum \(y\) have
a geometric description. The \textit{amoeba} of the line \(u+v=y\)
in \((\C^*)^2\) is its image under
\((u,v)\mapsto(\log|u|,\log|v|)\). It contains \((\log R,\log S)\)
exactly when \(|R-S|\le |y|\le R+S\)
\cite[Corollary~4.3]{FPT}.
\end{remark}

We first show that \(H'\) and \(G_a'\) have no common zero.
This calculation applies also to rational \(a\) in our interval.
By \eqref{eq:critical-laurent}, the zeros of \(G_a'\) are \(x=m\Delta\), where
\(\Delta=2\pi/(5\tau)\). If \(5\mid m\), then \(V_1=0\).
Otherwise \(|V_1|=|A||Y^4-1||U+4/U|\) lies between
\(3|A|\) and \(10|A|\). From the formulas of Section~\ref{sec:function},
\(19<|A|<22\) and \(0.95<\Delta<1\). For \(5\nmid m\) we obtain
\[
 e^x|V_1|>57e^{-4}>1\quad(m\ge-4),\qquad
 e^x|V_1|<220e^{-5.7}<1\quad(m\le-6).
\]
The remaining integer \(-5\) is a multiple of five. Hence
\(H'=X(-i+XV_1)\ne0\) at every zero of \(G_a'\). In particular,
\(G_a'(c)\ne0\) at every critical point of \(f_t\), and no
critical branch is constant.

A relation \(c_2=\lambda c_1+\nu\) would introduce the frequencies
\(\lambda b\) of \(f_t'(\lambda z+\nu)\), possibly outside \(\Gamma_0\).
In a larger group with basis \(\gamma_1,\ldots,\gamma_s\), we represent
\(b=\sum n_j\gamma_j\) by \(\prod T_j^{n_j}\), where \(T_j=e^{\gamma_jz}\).

\begin{lemma}\label{lem:irreducible}
In any finitely generated additive subgroup of \(\C\) containing
\(\Gamma_0\), the Laurent polynomial for \(f_t'\) is \textit{irreducible}
over every extension of \(\C(t)\). Thus in any factorisation one
factor is a nonzero scalar times a monomial.
\end{lemma}
\begin{proof}
Extend the \(\beta_i\) to a basis of the \(\Q\)-vector space
spanned by the group. Clearing denominators embeds its Laurent ring in
one obtained by adjoining independent variables and taking \(N\)-th
roots of the basic variables. Nonunits remain nonunits, since the
only units are scalar multiples of monomials. It suffices to prove
irreducibility in the larger ring.

Put \(X=x^N,\ Y=y^N,\ U=u^N,\ Z=v^N\). As a polynomial in \(v\)
the derivative becomes
\[
 it L_1(y^N)v^N+x^N\bigl(-i+x^N V_1(y^N,u^N)\bigr).
\]
The two coefficients are coprime in the Laurent ring in the other
variables, since the first depends only on \(y\) and the constant
term in the parentheses, as a polynomial in \(x\), is \(-i\). Over the
field of rational functions in \(y,u\) and the extra variables
over the given coefficient field, the polynomial in parentheses is square-free in \(x\), and has no
root at zero. Any of its irreducible factors gives Eisenstein's
criterion in \(v\). Gauss's lemma and inversion of the variables
give the assertion.
\end{proof}

\subsection{Independence of the orbit entries}
We work in the field of meromorphic \textit{germs} at a fixed
parameter, identifying functions that agree in a neighbourhood
of that parameter. This field contains the rational functions
\(\C(t)\) of the variable \(t\). For a subfield \(k\subset\C\),
a list of germs is \textit{linearly independent modulo constants}
over \(k\) if a linear combination with coefficients in \(k\) can
be constant only when all the coefficients vanish.

We use Ax's differential theorem \cite[Theorem~3]{Ax} with the
single derivation \(d/dt\). If \(v_1,\ldots,v_d\) are holomorphic
germs linearly independent over \(\Q\) modulo constants, then
\begin{equation}\label{eq:ax}
 \trdeg_{\C(t)}\C(t,v_1,\ldots,v_d,e^{v_1},\ldots,e^{v_d})\ge d .
\end{equation}
Here the \textit{transcendence degree} is the largest number of
elements algebraically independent over \(\C(t)\). Work in the field
of meromorphic germs at the base point, whose constants are \(\C\).
Since \((e^{v_i})'=v_i'e^{v_i}\) and the row
\((v_1',\ldots,v_d')\) has rank one, Ax's theorem gives
\(\trdeg_{\C}\C(v_1,\ldots,v_d,e^{v_1},\ldots,e^{v_d})\ge d+1\).
Adjoining \(t\) cannot lower this bound. Passing to the base
field \(\C(t)\) then subtracts one.

\begin{lemma}\label{lem:linear}
Distinct critical branches \(c_1(t),\ldots,c_m(t)\) are linearly
independent over \(\C\) modulo constants.
\end{lemma}
\begin{proof}
Suppose there is a relation with as few branches as possible.
Since no branch is constant, we can write
\[
 c_{r+1}=\nu+\lambda_1 c_1+\cdots+\lambda_r c_r,\qquad
 \lambda_i\ne0,
\]
where the first \(r\) branches are independent modulo constants.
Let \(\Gamma\) be the additive group generated by the \(\beta_j\)
and all \(\lambda_i\beta_j\). Choose an integer basis \(\gamma_1,\ldots,\gamma_s\),
and put \(E_i=(e^{\gamma_j c_i})_{j=1}^s\).
The \(rs\) germs \(\gamma_j c_i\) are independent over \(\Q\)
modulo constants. Indeed, collecting the coefficients of each
\(c_i\) first gives a relation among the branches and then, for
each \(i\), a rational relation among the \(\gamma_j\).
Thus \eqref{eq:ax} gives the lower bound in
\[
 rs\le\trdeg_{\C(t)}\C(t,c_1,\ldots,c_r,E_1,\ldots,E_r)
 \le r+r(s-1).
\]
For the upper bound, we count the \(r\) branches and at
most \(s-1\) coordinates from each \(E_i\), since these coordinates
satisfy \(f_t'(c_i)=0\). The bounds agree. In particular, over
\(K_1=\C(t,E_2,\ldots,E_r)\) exactly \(s-1\) coordinates of \(E_1\)
can be chosen algebraically independent.

Put \(d=\nu+\sum_{i=2}^r\lambda_i c_i\), so \(c_{r+1}=\lambda_1c_1+d\).
Since \(e^{bd}\in K_1\) for \(b\in\Lambda\), both
\[
 f_t'(z)\qquad\text{and}\qquad f_t'(\lambda_1 z+d)
\]
are Laurent polynomials over \(K_1\) for the group \(\Gamma\).
Both vanish at \(E_1\). The first is irreducible by
Lemma~\ref{lem:irreducible}. For the second, \(d\) itself need
not belong to \(K_1\). Extend the coefficient field temporarily to
the field of meromorphic germs and apply the lemma to
\(\lambda_1^{-1}\Gamma\). Translation by \(d\) acts by the character
twist \(e^{bz}\mapsto e^{bd}e^{bz}\) of \cite[Section~2.2]{Li},
now with values in this larger field. Rescaling by \(\lambda_1\)
identifies the resulting Laurent ring with that of \(\Gamma\).
Both operations are invertible. Irreducibility descends to \(K_1\),
since a Laurent polynomial with at least two terms remains a
nonunit under extension of the coefficient field.

Regard both polynomials as polynomials in the remaining coordinate
over the rational function field in the \(s-1\) independent
coordinates, clearing negative powers. The minimal polynomial of
their common nonzero root divides both. Gauss's lemma therefore
gives a common nonunit factor in the Laurent ring. By irreducibility
they differ only by a nonzero scalar times a monomial.

Multiplication by a monomial translates the frequency set. Thus
\(\lambda_1\Lambda=\Lambda+\eta\) for some \(\eta\).
The line \(\Re b=a\) is the only line containing twelve frequencies.
Thus \(\lambda_1\) is real and has modulus one by comparison of
diameters. Multiplication by \(-1\) would interchange the two extreme vertical
lines, containing one and twelve points, respectively. It follows
that \(\lambda_1=1\) and \(\eta=0\). Comparing coefficients now
gives \(e^{(b-b')d}=1\) for all frequencies \(b,b'\). In particular
\((a-1)d\) and \((b_3-b_2)d=i\tau d\) both lie in
\(2\pi i\mathbb Z\), so \(d=0\).
This contradicts the distinctness of \(c_1,c_{r+1}\).
\end{proof}

\begin{proposition}\label{prop:joint}
For distinct critical branches \(c_i\), the germs \(f_t^j(c_i)\),
\(1\le i\le m,\ j\ge0\), are jointly algebraically independent
over \(\C(t)\).
\end{proposition}
\begin{proof}
Put \(z_{ij}=f_t^j(c_i)\), and let \(E_{ij}\) denote the four
exponentials of \(\beta_\ell z_{ij}\). At time zero the critical equation gives one relation
among these four coordinates. By Lemma~\ref{lem:linear} and \eqref{eq:ax},
\[
 4m\le\trdeg_{\C(t)}\C(t,c_1,\ldots,c_m,E_{10},\ldots,E_{m0})
       \le m+3m .
\]
In each block the critical equation determines \(Z\) from \(X,Y,U,t\),
as \(G_a'(c_i)\ne0\). Thus the \(3m\) remaining coordinates and
the \(m\) critical points are independent over \(\C(t)\).
Substituting for \(Z\) in the first image gives
\[
 z_{i1}=H-H'L/L_1
    =-iX(1-L/L_1)+X^2(V-V_1L/L_1).
\]
This depends nontrivially on \(X\), since \(L(1)=1\) and \(L_1(1)=0\).
The blocks have separate variables. Hence the critical points and
all their first images are jointly independent over \(\C(t)\).

Suppose independence holds through time \(n\ge1\). Then the
\(4m(n+1)\) arguments \(\beta_\ell z_{ij}\), \(j\le n\), are
independent over \(\Q\) modulo constants. Indeed, a rational
relation would give a linear relation among the \(z_{ij}\) over
\(\C\) modulo constants, and the \(\beta_\ell\) are independent
over \(\Q\). All \(z_{ij}\) with \(j>0\) are obtained from \(t\) and the preceding block. Applying
\eqref{eq:ax} again gives
\[
 4m(n+1)
 \le \trdeg_{\C(t)}\C\bigl(t,c_1,\ldots,c_m,(E_{ij})_{j\le n}\bigr)
 \le m+3m+4mn .
\]
Equality leaves all \(4m\) coordinates at time \(n\) algebraically
independent over the field generated by \(t\), the critical points
and the earlier blocks. Each next image is a nonconstant Laurent
polynomial in its own four new variables. This proves the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arithmetic}]
The dependence of \(f_{t,a}\) on both parameters is holomorphic
locally. We show that the exceptional real parameters lie in a
countable union of zero sets of nontrivial real analytic functions
on open rectangles.

First consider a zero of multiplicity \(d\ge2\) of \(f_{t,a}'\).
Since \(\partial_z^{d+1}f_{t,a}\ne0\) there, the equation
\(\partial_z^d f_{t,a}(z)=0\) determines a local holomorphic branch
\(c(t,a)\) through this point. A zero of the same multiplicity nearby
requires \(f_{t,a}'(c(t,a))=0\). This is a nontrivial equation since
its \(t\)-derivative at the given point is \(iG_a'(c)\ne0\).
For each \(d\) a countable collection of such charts suffices by
second countability of the space of triples \((t,a,c)\).

For any finite ordered tuple of distinct simple critical points,
continue them on a small parameter rectangle by the implicit function
theorem. Again a countable collection of charts covers all such tuples,
using the space with coordinates \((t,a,c_1,\ldots,c_m)\).
A polynomial relation over \(\Q(t,a)\) gives, on clearing denominators,
a polynomial over \(\Q\) in \(t,a\) and finitely many orbit entries.
Its evaluation is not identically zero. Indeed, freeze \(a\) at a
transcendental real number in the rectangle. The polynomial remains
nonzero and Proposition~\ref{prop:joint} applies on this slice.
There are only countably many polynomials and lists of indices.
Taking squared absolute values gives the claimed real analytic
zero sets. Each has area zero by the one-variable identity theorem
and Fubini's theorem. Indeed, on some horizontal line the function
does not vanish identically, so only countably many vertical
lines can consist entirely of zeros. Thus simplicity and independence
hold for almost every parameter in \(\mathcal P\).

Take the set \(E\) from Proposition~\ref{prop:cantor} inside the
prescribed rectangle. Each exceptional zero set meets \(E\) in a
discrete, hence countable, set. Remove their union. The measure
\(\mu\) constructed there has no atoms, so a compact subset of the
remainder has positive measure. The support of the restricted
measure is compact, perfect and totally disconnected. It is a Cantor
set of positive Hausdorff dimension by the same ball estimate.
Proposition~\ref{prop:slow-wandering} and Theorem~\ref{thm:geometry}
apply to every one of its parameters, starting with \(W_{3J}\).
Inside the rectangle of Lemma~\ref{lem:trap}, the proof
of Theorem~\ref{thm:main} also applies to each parameter.
\end{proof}

\subsection{Branching of the return maps}
For a parameter from Theorem~\ref{thm:arithmetic}, we use only
two consequences of its arithmetic conclusion. All critical points
are simple, and \(f^n(c)\ne f^{n'}(c')\) whenever
\((c,n)\ne(c',n')\) and \(c,c'\) are critical points. Recall that the \textit{local degree} at \(z_0\) is the
order of the zero of \(f(z)-f(z_0)\) at \(z_0\).

\begin{corollary}\label{cor:branching}
For every parameter in the Cantor sets of
Theorem~\ref{thm:arithmetic}, the local degree of every iterate
is at most two throughout the plane. For \(j\ge J\) and \(n\ge1\), the proper map
\[
 f^{3n}:W_{3j}\longrightarrow W_{3j+3n}
\]
has degree \(2^n\), exactly \(2^n-1\) critical points and exactly
\(n\) critical values.
\end{corollary}
\begin{proof}
An orbit cannot encounter two critical points, even the same one
twice, since this would give equal entries with distinct indices.
The local degrees multiply and all critical points are simple.

By Theorem~\ref{thm:geometry} each three-step map has degree two
and its only critical point in the source is the centre of the
corresponding disk. Indeed a proper degree-two map between Jordan
domains has one critical point by Riemann--Hurwitz.
For \(0\le k<n\), the \(2^k\) preimages of \(c_{j+k}\) in \(W_{3j}\)
under \(f^{3k}\) are distinct since no positive iterate of a
critical point is critical. They all give the value \(f^{3(n-k)}(c_{j+k})\).
These \(n\) values are distinct, and the chain rule accounts for
all critical points. Their number is \(\sum_{k=0}^{n-1}2^k=2^n-1\).
\end{proof}

Take a regular value in \(W_{3j+3n}\) and pull it back one return
at a time within the indicated domains. This gives a rooted binary
tree of depth \(n\). Continuing the preimages along loops avoiding
the critical values permutes the leaves and respects the edges.
These permutations form the \textit{monodromy group}. For \(n=2\)
the four leaves form two pairs. We can switch the members of either
pair independently and can also interchange the pairs.

\begin{corollary}\label{cor:monodromy}
The monodromy group is the full automorphism group of the rooted
binary tree of depth \(n\).
\end{corollary}
\begin{proof}
This also follows from the theorem of Aksoy, Arici, Celorrio and
Gorkin \cite[Theorem~5.7 in the preprint]{AACG} after normalising
the Blaschke products. We give a direct argument. The case \(n=1\)
is clear. For \(n\ge2\) write the composition as \(G\circ F\), where
\(F\) is the first return in the sequence and \(G\) comprises the
remaining \(n-1\) returns. By Corollary~\ref{cor:branching},
\(G(F(c_j))\) is a regular value of \(G\) and \(c_j\) is the only
critical point of the composition over it. A small loop around
this value interchanges just one pair of sibling leaves.

Deleting the leaves projects the group onto the monodromy group
of \(G\), since loops can be perturbed to avoid the extra value.
By induction this is the full group of the shorter tree. It acts
transitively on the parents of the leaves, so conjugation gives
every sibling transposition. These generate the kernel of the
projection in the full tree group, proving the claim.
\end{proof}

For the corresponding result for a quadratic polynomial with
infinite postcritical orbit, see \cite[Theorem~1.10.2]{Pink}.

\subsection{Quadratic returns in disk coordinates}
For a parameter as in Theorem~\ref{thm:arithmetic}, put
\(U_j=W_{3j}\) for \(j\ge J\). By \eqref{geom:normal}, the
rescaled returns \(f^3:U_j\to U_{j+1}\) approach \(z\mapsto z^2\).
For a single return we can obtain \(z^2\) exactly by sending
the critical point and its value to zero. For two successive
returns this would require the same coordinate on \(U_{j+1}\)
to send both \(f^3(c_j)\) and \(c_{j+1}\) to zero.

Take Riemann maps \(\phi_j:U_j\to\D\) with \(\phi_j(c_j)=0\).
By choosing their rotations successively we obtain
\begin{equation}\label{eq:disk-return}
 B_j(z):=(\phi_{j+1}\circ f^3\circ\phi_j^{-1})(z)
   =\frac{z^2+\eta_j}{1+\overline{\eta_j}z^2},
 \qquad \eta_j=\phi_{j+1}(f^3(c_j)).
\end{equation}
Indeed, postcomposing \(B_j\) with \(w\mapsto(w-\eta_j)/(1-\overline{\eta_j}w)\)
gives a finite Blaschke product of degree two with a double zero at zero.
It is therefore a rotation times \(z^2\). Once \(\phi_j\) is fixed,
rotating \(\phi_{j+1}\) removes this factor.

For \(J\le i<m\), \eqref{core:inclusion} gives \(|f^{3(m-i)}(c_i)-c_m|\le
e^{-\delta x_{m-1}}e^{-kx_m}\). Schwarz's lemma on \(D_m\)
of radius \(e^{-kx_m}\) gives
\begin{equation}\label{eq:return-distance}
 \bigl|\phi_m(f^{3(m-i)}(c_i))\bigr|\le e^{-\delta x_{m-1}}
 \qquad (J\le i<m).
\end{equation}
Since \(f^3(c_j)\ne c_{j+1}\) by Theorem~\ref{thm:arithmetic},
taking \(i=j\) and \(m=j+1\) gives
\[
 0<|\eta_j|\le e^{-\delta x_j},\qquad
 \sup_{z\in\D}|B_j(z)-z^2|
 \le \frac{2|\eta_j|}{1-|\eta_j|}\longrightarrow0.
\]
Even this small displacement affects branching. By
Corollary~\ref{cor:branching}, \(B_{j+1}\circ B_j\) has three distinct
critical points, whereas \(z^4\) has only one.

We turn to Theorem~\ref{thm:quadratic-returns}. Its main difficulty
is that the gaps \(j_{\ell+1}-j_\ell\) in \eqref{eq:finite-model}
can be arbitrarily large. We first show how to recover a coordinate
at an intermediate step of a composition. For the holomorphic
counterpart see Wang \cite[Proposition~5.5 and Corollary~5.6 in
the preprint]{Wang}.

\begin{lemma}\label{lem:intermediate-coordinate}
Let \(A_2\circ A_1\) and \(P_2\circ P_1\) be compositions of proper
holomorphic maps between simply connected hyperbolic plane domains.
Suppose that \(u,v\) are quasiconformal homeomorphisms between the
respective source and target domains and that
\[
 v\circ A_2\circ A_1=P_2\circ P_1\circ u,\qquad \deg A_1=\deg P_1.
\]
Then there is a quasiconformal homeomorphism \(h\) between the
intermediate domains such that
\begin{equation}\label{eq:intermediate-coordinate}
 h\circ A_1=P_1\circ u,\qquad v\circ A_2=P_2\circ h,
 \qquad K(h)\le K(u),
\end{equation}
where \(K\) denotes maximal dilatation.
\end{lemma}
\begin{proof}
On a regular fibre of \(A_2\circ A_1\), group the points by
their images under \(A_1\), and likewise under \(P_1\circ u\).
Since \(u\) identifies this fibre with a regular fibre of
\(P_2\circ P_1\), the parts have sizes \(\deg A_1\) and
\(\deg P_1\), respectively, which are equal. By uniqueness
of path lifting, monodromy preserves both partitions. For the
second, use the corresponding loop under \(v\).

In disk coordinates \(A_2\circ A_1\) is a finite Blaschke product
of degree \(d\), say. Its restriction to the unit circle is a connected covering
of degree \(d\). Thus continuation around a circle of radius close
to one permutes all \(d\) sheets cyclically. Transporting the loop
to the chosen base point gives the same cycle up to conjugacy. Number the sheets by
\(\mathbb Z/d\mathbb Z\) in this order. The parts of a partition
invariant under translation are cosets of a subgroup. There is only
one subgroup of each order dividing \(d\), so the partitions agree.

The fibres agree also over exceptional values. If \(A_1(x)=A_1(x')=w\),
approximate \(w\) by points whose \(A_2\)-images are regular values
of the composite. By openness these points have lifts tending to
\(x\) and \(x'\). Thus \(P_1(u(x))=P_1(u(x'))\), and the converse
follows by symmetry. As both maps are open surjections, their
common fibres define a homeomorphism \(h\) satisfying the two
identities in \eqref{eq:intermediate-coordinate}. Off a finite
set, \(h\) is locally \(P_1\circ u\circ A_1^{-1}\) with conformal
outer maps. Removability of isolated points gives \(K(h)\le K(u)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quadratic-returns}]
Suppose we have a representation as in \eqref{eq:finite-model}.
All the coordinates have dilatation at most \(K_0=K(h_0)\).
Indeed, away from finitely many values we can write \(h_{\ell+1}\)
locally as the composition of \(h_\ell\) with conformal maps on
either side. Thus \(K(h_{\ell+1})\le K(h_\ell)\).

The degree in \eqref{eq:finite-model} is \(2^{j_{\ell+1}-j_\ell}\),
so each generator used has degree \(2^r\) for some \(r\ge1\).
If the first generator applied has degree \(2^r\), take it as
\(P_1\) in Lemma~\ref{lem:intermediate-coordinate} and take the
first \(r\) quadratic maps as \(A_1\). Repeating this for the
remaining factors splits the tail into consecutive blocks, each
represented by a single generator. By \eqref{eq:intermediate-coordinate}
the coordinates at the new endpoints still have dilatation at most
\(K_0\).

For each \(j\ge j_0\), record the generator representing the block
containing \(F_j\), the next generator and the position of \(F_j\)
within its block. There are only finitely many such records, since
each generator determines its block length. For each record
occurring with \(s_j>0\), fix one such occurrence at index \(i\).
Let \(j\) be any other occurrence of this record with \(s_j>0\).

The corresponding two-block compositions at \(j\) and \(i\) have the same expression
in disk coordinates. Composing the coordinates at \(j\) with the
inverse coordinates at \(i\) gives an equivalence at the two
endpoints with dilatation at most \(K_0^2\). Apply
Lemma~\ref{lem:intermediate-coordinate} successively to matching
quadratic steps. We obtain equivalences at every intermediate
domain with the same bound. Each equivalence of two quadratic
maps identifies their unique branch points. In particular the map
from \(U_{j+1}\) to \(U_{i+1}\) sends
\[
 F_j(c_j)\longmapsto F_i(c_i),\qquad c_{j+1}\longmapsto c_{i+1}.
\]
Including the next block ensures that this also holds when \(F_j\)
ends its block.

In each disk send the first point to zero and denote the image of
the second by \(\zeta_j\) or \(\zeta_i\), respectively. The resulting
disk homeomorphism fixes zero and sends \(\zeta_j\) to \(\zeta_i\).
Applying Mori's theorem \cite[pp.~156--157]{Mori} first at zero and
then at the nearest boundary point \(\zeta_j/|\zeta_j|\), we obtain
\[
 |\zeta_i|\le16|\zeta_j|^{1/K_0^2},\qquad
 1-|\zeta_i|\le16(1-|\zeta_j|)^{1/K_0^2}.
\]
Here the uniform H\"older estimate extends the map to the closed
disk, and properness sends the boundary to the boundary.
Since \(0<|\zeta_i|<1\), both \(|\zeta_j|\) and \(1-|\zeta_j|\)
have positive lower bounds for this record. Thus
\(s_j=d_{\D}(0,\zeta_j)\) is bounded above and away from zero.
There are only finitely many records and finitely many earlier indices.

If now \(s_j\to0\) along the whole sequence, the lower bound forces
\(s_j=0\) eventually. Conversely, if \(F_j(c_j)=c_{j+1}\) for all
large \(j\), the normalisation in \eqref{eq:disk-return} applies to
these maps with \(\eta_j=0\). It gives the required representation
with the single generator \(z\mapsto z^2\).
\end{proof}

\Needspace{11\baselineskip}
\begin{corollary}\label{cor:no-disk-model}
For a parameter as in Theorem~\ref{thm:arithmetic}, put \(U_j=W_{3j}\)
and let \(J\le j_0<j_1<\cdots\). There are no quasiconformal
homeomorphisms \(h_\ell:U_{j_\ell}\to\D\) for which all the maps
\[
 h_{\ell+1}\circ f^{3(j_{\ell+1}-j_\ell)}\circ h_\ell^{-1}
\]
are compositions of members of a fixed finite family of proper
holomorphic self-maps of \(\D\) of degree at least two.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:quadratic-returns} to \(F_j=f^3|_{U_j}\)
starting at \(J\). By conformal invariance and
\eqref{eq:disk-return}--\eqref{eq:return-distance},
\(s_j=d_{\D}(\eta_j,0)\to0\). But \(f^3(c_j)\ne c_{j+1}\)
for every \(j\ge J\) by Theorem~\ref{thm:arithmetic}. Thus the positive
distances have no positive lower bound. In fact, it would suffice
to know this noncoincidence for infinitely many \(j\).
\end{proof}

Near the boundary the situation is different. Take Riemann maps
\(\psi_j:U_j\to\D\) sending \(f^{3(j-J)}(c_J)\) to zero. Then
\(\psi_{j+1}\circ f^3\circ\psi_j^{-1}\) fixes zero and its critical
point \(\psi_j(c_j)\) tends to zero by \eqref{eq:return-distance}
and invariance of hyperbolic distance. Thus the critical points
stay in a compact subdisk. By Evdoridou, Fagella, Geyer and
Pardo-Sim\'on \cite[Theorems~4.4 and~4.6]{EFGP}, this sequence of
Blaschke products is \textit{uniformly hyperbolic} and admits
quasiconformal changes of coordinates intertwining the returns
with \(z^2\) on annuli near the unit circle. The obstruction in
Corollary~\ref{cor:no-disk-model} concerns the whole disk.

Theorem~\ref{thm:quadratic-returns} also applies to the polynomial
models of Evdoridou, Fagella, Geyer and Pardo-Sim\'on
\cite[Theorem~B and Section~7]{EFGP}. Take \(P(z)=z^2+b\), \(b\ne0\), and let
\(V_j\) be the domains bounded by the successive images of a
sufficiently large equipotential of \(P\). These nested Jordan
domains contain \(J(P)\) and exhaust \(\C\). Each restriction
\(P:V_j\to V_{j+1}\) is proper of degree two. The cited theorem
realises these maps conformally on a wandering orbit of an entire
function. Here \(s_j=d_{V_{j+1}}(b,0)>0\) tends to zero by
Schwarz--Pick, since every fixed disk about zero eventually lies
in \(V_{j+1}\). Thus even restrictions of a single polynomial can
require infinitely many generators in compatible disk coordinates.

\Needspace{8\baselineskip}
\section{Fast escape and Baker domains}\label{sec:zero-fast-area}

Let \(f\) be any sum of the form \eqref{eq:exponential-sum}.
We first control the diameter and degree of pullbacks of disks.
The diameter bound alone rules out Baker domains. For the area
estimate we consider the set of points whose orbits stay outside
a large disk. Univalent pullbacks allow us to exclude density
points of this set. When branching occurs, a large next iterate
forces the orbit close to a critical point. We use the degree
bound to estimate the area of points making such visits.

\Needspace{10\baselineskip}
\subsection{Pullbacks of disks}
Cancellation may make \(f(p)\) small even when some summands are
large. We therefore normalise by the modulus of the largest term.
Put \(\mathcal M(p)=\max_j |a_j e^{b_jp}|\). Then
\begin{equation}\label{area:eq:translate}
 \frac{f(p+u)}{\mathcal M(p)}
 =g_{\mathbf t}(u):=\sum_{j=1}^N t_j e^{b_ju},
 \qquad t_j=\frac{a_je^{b_jp}}{\mathcal M(p)}.
\end{equation}
The vectors \(\mathbf t(p)\) lie in the compact set
\(\mathcal K=\{\mathbf t\in\C^N:\max_j|t_j|=1\}\).
If \(m\) entries of \(\mathbf t\) are nonzero, the first \(m\)
derivatives of \(g_{\mathbf t}\) cannot all vanish at zero.
Indeed, on the corresponding columns the matrix
\((b_j^\ell)_{1\le\ell\le m}\) is a Vandermonde matrix times
an invertible diagonal matrix. To bound the number of terms
that can be comparable to \(\mathcal M(p)\) as it tends to infinity, set
\begin{equation}\label{area:eq:nu}
 \nu=\max_{\xi\in\C\,:\,\max_j\Re(b_j\xi)=1}
      \#\{j:\Re(b_j\xi)=1\}.
\end{equation}
Thus \(\nu\) is the largest number of conjugate frequencies on a
supporting line of \(K\) with the origin strictly on the inner side.
For instance, \(\nu=12\) in \eqref{eq:family}, and \(\nu\le2\)
if no three frequencies are collinear.

\begin{lemma}\label{area:lem:disk}
There are \(C_0,\delta_0>0\) such that for all sufficiently large
\(\mathcal M(p)\) and \(0<s<\delta_0\mathcal M(p)\), the
component \(U\) of \(f^{-1}(D(f(p),s))\) containing \(p\) is bounded
and simply connected. The map \(f:U\to D(f(p),s)\) is proper of degree
at most \(\nu\), and
\begin{equation}\label{area:eq:diam}
 \operatorname{diam} U\le C_0(s/\mathcal M(p))^{1/\nu}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose \(\mathcal M(p)\to\infty\) along a sequence for which
\(\mathbf t(p)\) converges. For each \(j\) with a nonzero
limiting coefficient, \eqref{area:eq:translate} gives
\(\Re(b_jp)=\log\mathcal M(p)+O(1)\).
Two such frequencies are linearly independent over \(\mathbb R\),
since \(b_k=\lambda b_j\) with \(\lambda\) real would force \(\lambda=1\).
If there are at least two, the two equations determine a limit
\(\xi\) of \(p/\log\mathcal M(p)\). Then \(\Re(b_j\xi)=1\)
for every nonzero entry and \(\Re(b_j\xi)\le1\) for all \(j\).
Thus at most \(\nu\) entries are nonzero.

For large \(\mathcal M(p)\) at least one of the first \(\nu\)
Taylor coefficients of \(g_{\mathbf t(p)}-g_{\mathbf t(p)}(0)\)
therefore has modulus bounded below by a fixed \(c>0\).
Otherwise compactness would give a limit with all these coefficients
zero, contradicting the Vandermonde argument.

We use this lower bound to find a circle about \(p\) on which
\(|f-f(p)|>s\). Write \(g=g_{\mathbf t(p)}\) and, for \(0<r<1\), put
\(L_r=\max_{1\le k\le\nu}|g^{(k)}(0)|r^k/k!\ge cr^\nu\).
At \(ru\) the Taylor remainder after degree \(\nu\) is uniformly
\(O(r^{\nu+1})\) for \(|u|\le1\), since \(\mathbf t(p)\in\mathcal K\). Thus
\[
 (g(ru)-g(0))/L_r=P(u)+O(r),
\]
where \(P(0)=0\), \(\deg P\le\nu\) and the largest coefficient
has modulus one. Each such polynomial is bounded away from zero
on some circle of radius in \([1/2,1]\). The same circle works for
nearby polynomials, so compactness gives a uniform lower bound
\(\eta>0\) on a circle depending on \(P\).

Take \(r=(4s/(c\eta\mathcal M(p)))^{1/\nu}\), choosing \(\delta_0\)
small enough that \(r<1\) and the error is at most \(\eta/2\).
On the corresponding circle about \(p\) we have
\(|f-f(p)|\ge\eta\mathcal M(p)L_r/2\ge2s\).
Thus \(U\) lies inside this circle and has diameter at most \(2r\).
Since the boundary maps to the boundary, the restriction is proper
and onto. Its degree counts the zeros of \(f-f(p)\) in \(U\) with
multiplicity, at most \(\nu\) by Rouch\'e's theorem on the circle.
The maximum principle for \(f-f(p)\) puts the interior of any
Jordan curve in \(U\) entirely in \(U\), proving simple connectivity.
\end{proof}

\begin{proposition}\label{prop:no-baker}
An exponential sum of the form \eqref{eq:exponential-sum} has no Baker domains.
\end{proposition}
\begin{proof}
Suppose that \(U\) is a Baker domain of period \(p\) and put \(g=f^p\).
Since \(F(g)=F(f)\) \cite[Theorem~3.1(c)]{BR}, \(U\) is an invariant
Fatou component of \(g\). By Baker's invariant curve theorem
\cite[Theorem~2]{Baker}, there is a curve \(\gamma\) in \(U\)
tending to infinity such that \(g(\gamma)\subset\gamma\) and
\(|g(z)|\asymp |z|\) on \(\gamma\).
Thus \(g^2(z)\to\infty\) along \(\gamma\). All curves
\(\gamma_j=f^j\circ\gamma\), \(0\le j\le 2p\), tend to infinity,
since \(f^{2p-j}\) is bounded on compact sets.

We need a long subpath on which one application of \(f\) increases
the modulus by at most a fixed factor. For large \(R\), stop
\(\gamma_0,\ldots,\gamma_{p-1}\) at the first parameter at which
any one of them reaches modulus \(R\). On a curve reaching this
modulus let \(E_R\) run from its last crossing of \(|z|=R/2\) to
the stopping point. Its image lies in \(\overline D(0,R)\) unless
the curve is \(\gamma_{p-1}\). In that case the image is part of
\(g\circ\gamma\) and lies in \(\overline D(0,CR)\) by Baker's estimate.
As the initial parameter of \(E_R\) tends to infinity, we obtain
\[
 \sup_{E_R}|f|\le CR,\qquad
 \inf_{E_R}|f|\to\infty,\qquad \inf_{E_R}|f^2|\to\infty .
\]
For \(z\in E_R\), the component of \(f^{-1}(D(f(z),3CR))\)
through \(z\) contains all of \(E_R\) and hence has diameter at
least \(R/2\). Also \(\mathcal M(z)\ge |f(z)|/N\to\infty\) uniformly.
If \(3CR<\delta_0\mathcal M(z)\), Lemma~\ref{area:lem:disk} would
bound this diameter by \(C_0\delta_0^{1/\nu}\). Thus
\(\mathcal M(z)\le3CR/\delta_0\).

We now show that \(f(E_R)\) crosses a ray on which \(f\) is bounded.
On \(E_R\) we have \(0<\max_k\Re(b_kz)\le\log R+O(1)\).
Taking a maximising \(k\) and dividing by \(|z|\ge R/2\) puts
\(z/|z|\) within \(O(\log R/R)\) of one of the finitely many unit
vectors \(v\) satisfying \(\Re(b_kv)=0\) for some \(k\).
These neighbourhoods are disjoint for large \(R\), so by connectedness
and passage to a subsequence we may fix \(v\). Letting \(R\to\infty\)
gives \(\Re(b_kv)\le0\) for all \(k\).

Write \(z=v(u+iw)\), with \(u,w\) real. Uniformly on \(E_R\) we have
\(w=O(\log R)\) and \(u=|z|+O((\log R)^2/R)\).
Terms with \(\Re(b_kv)<0\)
tend uniformly to zero, and the remaining terms have moduli
\(|a_k|e^{-\lambda_k w}\), where \(b_kv=i\lambda_k\).
Since \(\inf_{E_R}|f|\to\infty\), we have \(\inf_{E_R}|w|\to\infty\).
After passing to a subsequence, \(w\) has fixed sign. The dominant
term is the one with smallest \(\lambda_k\) if \(w>0\) and largest
\(\lambda_k\) if \(w<0\). It is unique since the frequencies are distinct. For this \(k\),
\(f(z)=a_k e^{b_kz}(1+o(1))\) uniformly on \(E_R\).
A continuous argument of \(f\) along the path is therefore
\(\arg a_k+\lambda_k u+o(1)\). Its change between the endpoints
is \(\lambda_k R/2+o(R)\), with \(\lambda_k\ne0\).
Thus \(f(E_R)\) meets the ray \(\mathbb R_+v\), on which
\(|f|\le\sum_k|a_k|\), contradicting \(\inf_{E_R}|f^2|\to\infty\).
\end{proof}

In the area argument we shall count critical points in disks of
a fixed radius. Applying Nazarov's zero estimate to \(f'\), which
has the same frequencies as \(f\), gives the following bound.
\begin{lemma}[{\cite[Lemma~4.2]{Naz}}]\label{area:lem:count}
Every disk of radius \(s>0\) contains at most
\(J_s=4(N-1)+7s\max_k|b_k|\) critical points of \(f\).
\end{lemma}

\subsection{Univalent pullbacks and density}
We follow the density argument of Eremenko and Lyubich
\cite[Theorem~7]{EL} where univalent pullbacks are available.
Suppose henceforth that \(f\) tends to zero in a sector of positive
opening. Choose a narrower open sector \(S\) with vertex at zero
whose closure lies in the given sector outside a large disk.
Then \(|f|<R_*\) on \(S\) for some \(R_*>0\).

\begin{lemma}\label{area:lem:hole}
There are \(b,r>0\) such that every disk \(D(p,b)\) contains a disk
\(H\) of radius \(r\) with \(f^2(H)\subset D(0,R_*)\).
\end{lemma}
\begin{proof}
For each \(\mathbf t\in\mathcal K\), the nonconstant entire function
\(g_{\mathbf t}\) in \eqref{area:eq:translate} takes a value in \(S\).
Otherwise \(1/(g_{\mathbf t}-w)\) would be bounded and entire for
any \(w\in S\), contrary to Liouville's theorem. By joint continuity
there is a disk in the \(u\)-plane which \(g_{\mathbf t'}\) maps
into \(S\) for all \(\mathbf t'\) near \(\mathbf t\).
Compactness gives a finite list of such disks. Shrink them to a
common radius \(r>0\) and choose \(b\) so that all lie in \(D(0,b)\).

For each \(p\), translate the disk corresponding to \(\mathbf t(p)\)
by \(p\) to obtain \(H\). By \eqref{area:eq:translate},
\(f(H)\subset\mathcal M(p)S=S\), as required.
\end{proof}

Let \(U(p)\) be the component of \(f^{-1}(D(f(p),4b))\) through \(p\).
Fix \(0<\varepsilon<b/4\). As \(|f(p)|\le N\mathcal M(p)\), we can choose
\(R>R_*\) by Lemma~\ref{area:lem:disk} so that for \(|f(p)|>R\) the map
\(f:U(p)\to D(f(p),4b)\) is proper of degree at most \(\nu\) and
\begin{equation}\label{area:eq:scale}
 \operatorname{diam} U(p)\le C_1|f(p)|^{-1/\nu}<\varepsilon,
 \qquad C_1=C_0(4bN)^{1/\nu}.
\end{equation}
Write \(z_j=f^j(z)\) and set
\(S_R=\{z:|z_j|>R\text{ for all }j\ge0\}\).
For \(z\in S_R\), call \(j\) a \emph{critical time} if \(U(z_j)\)
contains a critical point of \(f\). At every other time the proper
map \(f:U(z_j)\to D(z_{j+1},4b)\) is an unramified covering of a
disk, hence a conformal bijection.

\begin{proposition}\label{area:prop:good}
Suppose \(z\in S_R\) and \(0=n_0<n_1<\cdots\) are integers such that,
for every \(k\), \(f^{n_{k+1}-n_k}\) has an inverse branch
\[
 g_k:D(z_{n_{k+1}},4b)\longrightarrow D(z_{n_k},\varepsilon),
 \qquad g_k(z_{n_{k+1}})=z_{n_k}.
\]
Then \(z\) is not a density point of \(S_R\). In particular, the points
of \(S_R\) with only finitely many critical times form a null set.
\end{proposition}
\begin{proof}
The composition \(G_k=g_0\circ\cdots\circ g_{k-1}\) is univalent
on \(D(z_{n_k},4b)\) and takes its centre to \(z\).
By Cauchy's estimate and the chain rule,
\(0<r_k:=|G_k'(z_{n_k})|\le(\varepsilon/b)^k\to0\).
On \(D(z_{n_k},b)\), Koebe distortion gives \(|G_k'|\asymp r_k\).

\Needspace{5\baselineskip}
Apply Lemma~\ref{area:lem:hole} at \(p=z_{n_k}\).
Then \(G_k(H)\subset D(z,Cr_k)\) has area at least \(c r_k^2\).
It misses \(S_R\), since its points enter \(D(0,R_*)\) after
\(n_k+2\) iterates. Thus a proportion at least \(c/(\pi C^2)\)
of each \(D(z,Cr_k)\) lies outside \(S_R\), excluding density at \(z\).

If there are no critical times, we can take \(n_k=k\).
Thus almost every point of \(S_R\) has a critical time by the
Lebesgue density theorem. A point with only finitely many critical
times eventually enters the exceptional null set. Its pullbacks are
null by local inversion off the discrete critical set.
\end{proof}

\subsection{The rate of escape at critical times}
Almost every point of \(S_R\) thus has infinitely many critical
times. If \(n\) is such a time, a large value of \(|z_{n+1}|\) forces \(z_n\)
into a small disk about a critical point. To estimate the area of
its pullback we use the following consequence of Dubinin's annulus
inequality.
\begin{lemma}[Dubinin {\cite[Theorem~1, (3)]{Dubinin}}]\label{area:lem:area}
Let \(P\) be a nonconstant entire function and \(\Omega\) a bounded
component of \(P^{-1}(\D)\) on which \(P\) has degree \(d\). For \(0<t<1\),
\begin{equation}\label{area:eq:dub}
 \area\{z\in\Omega:|P(z)|<t\}\le t^{2/d}\area(\Omega).
\end{equation}
\end{lemma}
\begin{proof}
For a regular level \(t\) of \(|P|\) put
\(E=\{z\in\Omega:|P(z)|\le t\}\). By regularity and the maximum
principle, \(E\) is a finite union of disjoint closed Jordan disks,
each containing a zero. Hence \(D=\Omega\setminus E\) is connected
and \(P\) maps \(D\) properly onto \(t<|w|<1\) with degree \(d\).
As \(|P|=1\) on \(\partial\Omega\), the complementary components
of \(D\) bordering the inner level are precisely the disks in \(E\).
Thus \(\infty\notin E\). Dubinin's inequality with \(t_1=t\),
\(t_2=1\) and \(n=d\) gives \(t^{-2/d}\area(E)\le\area(E\cup D)=
\area(\Omega)\) (see also \cite[(1.1)]{PR}). Taking regular levels increasing
to \(t\) proves \eqref{area:eq:dub} for every \(t\in(0,1)\).
\end{proof}

\begin{proposition}\label{area:prop:time}
Suppose \(f\) tends to zero in a sector of positive opening
and let \(\nu\) be as in \eqref{area:eq:nu}.
For almost every \(z\in I(f)\) there are infinitely many \(n\ge1\) with
\begin{equation}\label{area:eq:rate}
 |f^n(z)|<(n+1)^{\nu^n}.
\end{equation}
\end{proposition}
\begin{proof}
Fix a closed disk \(E\). For almost every \(z\in S_R\cap E\)
we shall prove \eqref{area:eq:rate} \emph{one step after} every
sufficiently late critical time.
Suppose \(n\) is a critical time and \(|z_{n+1}|\ge(n+2)^{\nu^{n+1}}\).
Choose a critical point \(c\in U(z_n)\). Then \eqref{area:eq:scale}
gives \(|z_n-c|\le C_1|z_{n+1}|^{-1/\nu}\le C_1(n+2)^{-\nu^n}\), so
\begin{equation}\label{area:eq:target}
 z_n\in D(c,s_n),\qquad s_n=2C_1(n+2)^{-\nu^n}.
\end{equation}
The exponent \(\nu^n\) compensates for the possible degree of
\(f^n\) when we pull this disk back to time zero.

Take \(n\) large enough that \(s_n<b\). For each critical point \(c\)
retain the components \(\Omega\) of \((f^n)^{-1}(D(c,b))\)
containing a point \(z\in S_R\cap E\) with \(z_n\in D(c,s_n)\).
The exceptional points just described belong to
\[
 B_n(E)=\bigcup_{(c,\Omega)}
        \bigl(\Omega\cap(f^n)^{-1}(D(c,s_n))\bigr),
\]
where the union runs over the retained pairs.

\Needspace{7\baselineskip}
To bound the degree on \(\Omega\), fix one such \(z\) and put
\(V_n=D(c,b)\subset D(z_n,2b)\). Let \(V_j\) be the component of
\(f^{-1}(V_{j+1})\) through \(z_j\) for \(j=n-1,\ldots,0\).
Whenever \(V_{j+1}\subset D(z_{j+1},4b)\), we have
\(V_j\subset U(z_j)\subset D(z_j,\varepsilon)\) by \eqref{area:eq:scale}.
Since \(V_j\) is a relatively closed component of the preimage of
\(V_{j+1}\) under the proper map on \(U(z_j)\), the restriction
\(f:V_j\to V_{j+1}\) is proper of degree at most \(\nu\).
The induction continues since \(\varepsilon<4b\).

Since \(f^n(V_0)\subset D(c,b)\) and \(z\in V_0\), we have
\(V_0\subset\Omega\). Conversely, \(f^j(\Omega)\) is connected
and contains \(z_j\), so downward induction gives \(f^j(\Omega)\subset V_j\).
Thus \(V_0=\Omega\), \(f^n:\Omega\to D(c,b)\) is proper of degree
at most \(\nu^n\), and \(\Omega\subset D(z,\varepsilon)\subset
E_\varepsilon:=\{w:\dist(w,E)<\varepsilon\}\).
\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\definecolor{accent}{RGB}{14,99,109}
\definecolor{inkblue}{RGB}{48,76,121}
\begin{scope}[xshift=0cm]
 \draw[inkblue,thick,rounded corners=10pt,fill=blue!4]
 (-1.48,-.5) .. controls (-1.36,.65) and (-.75,1.10) .. (-.08,.96)
 .. controls (.38,.98) and (1.36,.62) .. (1.30,.07)
 .. controls (1.30,-.70) and (.50,-.71) .. (.06,-.76)
 .. controls (-.57,-.89) and (-1.05,-.66) .. cycle;
 \draw[accent,fill=accent!25](-.83,.18) ellipse (.28 and .16);
 \draw[accent,fill=accent!25](.37,-.21) ellipse (.22 and .13);
 \fill (-.83,.18) circle (1.4pt); \node[above] at (-.83,.20){\(z\)};
 \node at (0,-1.23){one source component \(\Omega\)};
\end{scope}
\draw[->,thick] (1.48,.18)--(3.28,.18) node[midway,above]{\(f^n\)};
\begin{scope}[shift={(4.48,.16)}]
 \draw[inkblue,thick,fill=blue!4](0,0) circle (.94);
 \draw[accent,thick,fill=accent!25](0,0) circle (.33);
 \fill (0,0) circle (1.2pt) node[below left=0pt]{\(c\)};
 \fill (.21,.15) circle (1.2pt) node[above right=0pt]{\(z_n\)};
 \node at (0,-1.39){\(D(c,s_n)\subset D(c,b)\)};
\end{scope}
\end{tikzpicture}
\caption{The pullback of a disk about a critical point.}\label{fig:area-pullback}
\end{figure}

For the combined area of the preimages of \(D(c,s_n)\) inside
\(\Omega\) (Figure~\ref{fig:area-pullback}), apply \eqref{area:eq:dub}
to \(P=(f^n-c)/b\). Since \(s_n/b<1\) and the degree is at most \(\nu^n\),
\[
 \area\bigl(\Omega\cap(f^n)^{-1}(D(c,s_n))\bigr)
 \le (s_n/b)^{2/\nu^n}\area(\Omega).
\]

The family is countable, since the critical set is discrete and the
components for each fixed centre are disjoint open sets.
Components for different centres may overlap. If \(w\in\Omega\)
then \(c\in D(f^n(w),b)\), and for each fixed \(c\) at most one
component contains \(w\). Thus Lemma~\ref{area:lem:count} gives
\[
 \sum_{(c,\Omega)}\mathbf{1}_\Omega(w)
 \le J_b\mathbf{1}_{E_\varepsilon}(w).
\]
Integrating and summing the preceding area estimates gives
\begin{equation}\label{area:eq:budget}
 \area B_n(E)\le J_b\area(E_\varepsilon)(s_n/b)^{2/\nu^n}
 =J_b\area(E_\varepsilon)\frac{(2C_1/b)^{2/\nu^n}}{(n+2)^2}.
\end{equation}
Thus \(\sum_n\area B_n(E)<\infty\). By Borel--Cantelli and
Proposition~\ref{area:prop:good}, almost every point of \(S_R\cap E\)
belongs to only finitely many \(B_n(E)\) but has infinitely many
critical times. At all sufficiently late ones we have
\(|z_{n+1}|<(n+2)^{\nu^{n+1}}\).

Exhaust the plane by disks to obtain \eqref{area:eq:rate} almost
everywhere on \(S_R\). Every \(z\in I(f)\) has \(f^q(z)\in S_R\)
for some \(q\ge0\). The bound at time \(n\) for \(f^q(z)\) implies
the bound at time \(n+q\) for \(z\), since \((n+1)^{\nu^n}\) increases with \(n\).
The countably many pullbacks of the exceptional set are null.
\end{proof}

Now let \(R>0\) be any radius with \(M(r)>r\) for \(r\ge R\).
Following Rippon and Stallard \cite[Definition~1.1]{RS}, define
the \(L\)-th \textit{level} of \(A(f)\) by
\[
 A_R^L(f)=\{z\in\C:|f^n(z)|\ge M^{n+L}(R)
                  \text{ whenever }n\ge0\text{ and }n+L\ge0\},
 \qquad L\in\mathbb Z.
\]

\Needspace{6\baselineskip}
\begin{corollary}\label{area:cor:levels}
Suppose \(f\) tends to zero in a sector of positive opening.
For every \(L\in\mathbb Z\), almost every \(z\in I(f)\) violates
infinitely many of the inequalities defining \(A_R^L(f)\).
In fact, for almost every \(z\in I(f)\) and all \(\varepsilon>0\)
and \(L\in\mathbb Z\),
\[
 |f^n(z)|<M^{\lfloor\varepsilon n\rfloor+L}(R)
 \quad\text{for infinitely many }n.
\]
In particular, \(\area(A_R^L(f))=0\) for every \(L\in\mathbb Z\).
\end{corollary}
\begin{proof}
Fix \(z\) satisfying \eqref{area:eq:rate} infinitely often.
Given \(\varepsilon>0\) and \(L\in\mathbb Z\), choose \(d>1\)
with \(d^\varepsilon>\nu\). Since \(f\) is transcendental we can
take \(m\) with \(M^m(R)>1\) and \(M(r)\ge r^d\) for \(r\ge M^m(R)\).
For large \(n\),
\[
 \log M^{\lfloor\varepsilon n\rfloor+L}(R)
 \ge d^{\lfloor\varepsilon n\rfloor+L-m}\log M^m(R)
 >\nu^n\log(n+1).
\]
The same subsequence therefore works for every \(\varepsilon,L\).
Only the number of initial omissions depends on them.
Taking \(\varepsilon=1\) excludes \(z\) from every level,
each of which lies in \(I(f)\).
\end{proof}

\Needspace{7\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:zero-fast-area}]
Proposition~\ref{prop:no-baker} excludes Baker domains.
Under the sector hypothesis,
\(A(f)=\bigcup_{L\ge0}A_R^{-L}(f)\) has zero area by
Corollary~\ref{area:cor:levels}.
Since \(\partial I(f)=\partial A(f)=J(f)\), each Fatou component
meeting \(I(f)\) lies in \(I(f)\), and similarly for \(A(f)\).
But \(A(f)\) has empty interior, so every escaping component
escapes slowly. It wanders since otherwise it would eventually
enter a Baker domain.
\end{proof}

\FloatBarrier

\Needspace{17\baselineskip}
\appendix
\section{The escaping set of a two-term sum}\label{app:two-term}
\begin{theorem}\label{app:two-term-area}
For \(f(z)=e^{-z}+e^{-iz}\), we have \(\area(I(f))=0\).
\end{theorem}

\begin{proof}
Both summands decay on closed subsectors of the fourth quadrant.
Use the notation of Section~\ref{sec:zero-fast-area} with \(R\)
sufficiently large. Solving \(f'(z)=0\) gives
\[
 t_k=\pi/4+\pi k,\qquad c_k=(-1+i)t_k,\qquad
 f(c_k)=\sqrt2(-1)^k e^{t_k}\qquad(k\in\mathbb Z).
\]
Thus the critical points lie on \(L=\{z:\Re z+\Im z=0\}\)
and the critical values are real.

Take \(z_0\in S_R\) and put \(U_0=U(z_0)\).
If \(U_0\) contains no critical point, we can pull back
\(D(z_1,4b)\) univalently in one step (Figure~\ref{app:fig:inverse-branches}).
Otherwise \(|\Im z_1|<4b\) since \(f(U_0)\) contains a real critical value.
As \(|z_2|>R>1+e^{4b}\), we have \(\Re z_1<0\). Thus
\(\Re z_1\le-|z_1|+|\Im z_1|<-R+4b\), so
\(W_1=U(z_1)\subset D(z_1,\varepsilon)\)
misses \(L\) and maps conformally onto \(D(z_2,4b)\).

In fact \(W_1\) also misses the real axis. If \(v\in W_1\) were real,
then \(v<0\), \(|v|>R-4b-\varepsilon\) and \(|z_2-f(v)|<4b\).
As \(\Re f(v)\ge e^{|v|}-1\)
and \(|\Im f(v)|\le1\), this gives \(\Re z_2>0\) and
\(|\Im z_2|<1+4b\), whence \(|z_3|\le1+e^{1+4b}<R\).
Thus \(W_1\) contains no critical value. Its pullback \(W_0\)
through \(z_0\) lies in \(U_0\) and maps properly and conformally
onto \(W_1\). This gives the required inverse in two steps.

Repeating from each new endpoint gives the times in
Proposition~\ref{area:prop:good}. No point of \(S_R\) is a density
point of \(S_R\), so \(\area(S_R)=0\).
Every escaping point eventually enters \(S_R\), so the result follows
by taking countably many pullbacks.
\end{proof}

\begin{figure}[H]
\centering
\resizebox{.94\linewidth}{!}{%
\begin{tikzpicture}[
  x=1cm,y=1cm,>=stealth,
  every node/.style={font=\small},
  forward/.style={->,draw=branchink,line width=.8pt},
  inverse/.style={->,draw=branchblue,line width=1pt},
  bound/.style={draw=branchmuted!72,dashed,line width=.65pt},
  component/.style={fill=branchteal!19,draw=branchteal,line width=.8pt},
  target/.style={fill=branchblue!12,draw=branchblue,line width=.8pt},
  dot/.style={circle,fill=branchink,inner sep=1.3pt},
  region/.style={fill=branchink!3,draw=branchink!17,rounded corners=5pt}
]
\definecolor{branchink}{HTML}{172D3B}
\definecolor{branchmuted}{HTML}{4E6271}
\definecolor{branchteal}{HTML}{08747C}
\definecolor{branchblue}{HTML}{34598A}
\definecolor{branchorange}{HTML}{A85018}
\path[use as bounding box] (0,-.22) rectangle (17.20,6.02);

\filldraw[region] (.08,3.32) rectangle (17.12,5.97);
\node[anchor=west,font=\small\bfseries] at (.33,5.68)
  {(a) No critical point in \(U_0\)};
\node[anchor=east,text=branchblue] at (16.88,5.68) {\(m=1\)};

\begin{scope}[shift={(3.20,4.53)}]
  \draw[bound] (0,0) circle (.75);
  \path[component]
    (-.52,-.05) .. controls (-.64,.28) and (-.18,.56) .. (.08,.43)
    .. controls (.56,.46) and (.62,.13) .. (.44,-.23)
    .. controls (.26,-.51) and (-.15,-.55) .. (-.37,-.33)
    .. controls (-.53,-.30) and (-.57,-.14) .. (-.52,-.05) -- cycle;
  \node[dot] at (0,0) {};
  \node at (-.20,.15) {\(z_0\)};
  \node[text=branchteal] at (.04,-.24) {\(U_0\)};
  \node[text=branchmuted] at (0,-.98) {\(U_0\subset D(z_0,\varepsilon)\)};
\end{scope}
\begin{scope}[shift={(13.82,4.53)}]
  \draw[target] (0,0) circle (.77);
  \node[dot] at (0,0) {};
  \node at (0,.22) {\(z_1\)};
  \node[text=branchblue] at (0,-.98) {\(D(z_1,4b)\)};
\end{scope}
\draw[forward] (4.24,4.77) -- (12.76,4.77)
  node[midway,above=1pt] {\(f\) maps \(U_0\) conformally onto \(D(z_1,4b)\)};
\draw[inverse] (12.76,4.22) -- (4.24,4.22)
  node[midway,below=1pt,text=branchblue] {\(g=(f|_{U_0})^{-1}\)};

\filldraw[region] (.08,-.17) rectangle (17.12,3.20);
\node[anchor=west,font=\small\bfseries] at (.33,2.92)
  {(b) The critical point \(c\) lies in \(U_0\)};
\node[anchor=east,text=branchblue] at (16.88,2.92) {\(m=2\)};

\begin{scope}[shift={(2.81,1.84)}]
  \draw[bound] (0,0) circle (.78);
  \path[fill=branchmuted!16,draw=branchmuted,line width=.7pt]
    (-.62,-.05) .. controls (-.66,.34) and (-.49,.47) .. (-.27,.43)
    .. controls (-.02,.38) and (.12,.59) .. (.37,.52)
    .. controls (.74,.43) and (.74,.12) .. (.62,-.20)
    .. controls (.51,-.47) and (.18,-.54) .. (-.09,-.51)
    .. controls (-.39,-.51) and (-.56,-.33) .. (-.62,-.05) -- cycle;
  \path[component]
    (-.50,-.09) .. controls (-.52,.12) and (-.33,.32) .. (-.11,.28)
    .. controls (.16,.30) and (.27,.14) .. (.28,-.07)
    .. controls (.29,-.30) and (.05,-.40) .. (-.17,-.38)
    .. controls (-.40,-.39) and (-.50,-.28) .. (-.50,-.09) -- cycle;
  \node[dot] at (0,0) {};
  \node at (-.23,.11) {\(z_0\)};
  \node[text=branchteal] at (-.13,-.22) {\(W_0\)};
  \fill[branchorange] (.43,.18) circle (1.35pt);
  \node[text=branchorange] at (.44,.37) {\(c\)};
  \node[text=branchmuted] at (.43,-.18) {\(U_0\)};
  \node[text=branchmuted] at (0,-1.00) {\(W_0\subset U_0\subset D(z_0,\varepsilon)\)};
\end{scope}
\begin{scope}[shift={(8.31,1.84)}]
  \draw[bound] (0,0) circle (.78);
  \path[component]
    (-.53,-.14) .. controls (-.60,.25) and (-.31,.49) .. (.02,.43)
    .. controls (.39,.49) and (.51,.16) .. (.48,-.06)
    .. controls (.41,-.46) and (.12,-.45) .. (-.19,-.44)
    .. controls (-.37,-.44) and (-.55,-.31) .. (-.53,-.14) -- cycle;
  \node[dot] at (0,0) {};
  \node at (-.21,.17) {\(z_1\)};
  \node[text=branchteal] at (0,-.24) {\(W_1\)};
  \draw[branchorange,line width=.75pt] (1.01,.66)
    node[above=1pt,text=branchorange] {\(L\)} -- (2.06,-.39);
  \node[text=branchmuted] at (0,-1.00) {\(W_1\subset D(z_1,\varepsilon)\)};
\end{scope}
\begin{scope}[shift={(14.42,1.84)}]
  \draw[target] (0,0) circle (.80);
  \node[dot] at (0,0) {};
  \node at (0,.22) {\(z_2\)};
  \node[text=branchblue] at (0,-1.00) {\(D(z_2,4b)\)};
\end{scope}
\draw[forward] (3.82,2.03) -- (7.26,2.03)
  node[midway,above=1pt] {\(f\)};
\draw[forward] (10.37,2.03) -- (13.36,2.03)
  node[midway,above=1pt] {\(f\)};
\draw[inverse] (14.42,.02) -- (2.81,.02)
  node[midway,above=0pt,text=branchblue] {\(g=(f^2|_{W_0})^{-1}\)};
\end{tikzpicture}
}
\caption{One- and two-iterate inverse branches.}
\label{app:fig:inverse-branches}
\end{figure}

\Needspace{5\baselineskip}
\noindent\textit{Exercise.}
Let \(f(z)=Ae^{-z}+Be^{-iz}\), where \(A,B\in\mathbb C\setminus\{0\}\).
Show that \(I(f)\) has zero area. The two-step argument need not
apply, since the critical points and values may lie on the same line.
For a first reduction, take a critical point \(c\) and conjugate by
\(T(z)=c+\pi(-1+i)z\). The critical points of \(T^{-1}fT\) are the
integers and its critical values are of the form
\(u+v(-e^\pi)^k\). Consider first visits and subsequent returns to
small neighbourhoods of the large positive integers.

\FloatBarrier
\Needspace{6\baselineskip}
\renewcommand{\bibliofont}{\fontsize{8.6}{10}\selectfont}

\end{document}